\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Badkobeh-Ochem Word b\_5: 4n+1 Complexity \& Crit. Exp. (5+sqrt(5))/4},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68R15, 37B10, 11B85, 68V20},
  pdfkeywords={morphic words, factor complexity, critical exponent, interval exchanges, Sturmian and Rote words, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Rel}{\operatorname{Rel}}
\newcommand{\gfib}{g_{\mathrm{fib}}}
\newcommand{\grf}{g_{\mathrm{rf}}}
\newcommand{\fib}{\mathbf{f}}
\newcommand{\rote}{\mathbf{r}}
\newcommand{\sfib}{\sigma_{\mathrm{fib}}}
\newcommand{\Par}{\pi}
\newcommand{\Lang}{\mathcal{L}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{b5_prefix_27}{012342104230104210123010423}{%
  \ifstrequal{#1}{bound_lhs_405}{405}{%
  \ifstrequal{#1}{bound_lhs_6561}{6561}{%
  \ifstrequal{#1}{bound_rhs_484}{484}{%
  \ifstrequal{#1}{bound_rhs_6125}{6125}{%
  \ifstrequal{#1}{box_c2_b5}{9}{%
  \ifstrequal{#1}{box_c2_gfib}{3}{%
  \ifstrequal{#1}{box_c2_grf}{4}{%
  \ifstrequal{#1}{box_c2_pi3}{5}{%
  \ifstrequal{#1}{box_grf10}{0110110010}{%
  \ifstrequal{#1}{box_len}{44}{%
  \ifstrequal{#1}{branch_bounded}{70}{%
  \ifstrequal{#1}{branch_extremal}{8}{%
  \ifstrequal{#1}{branch_growing}{1938}{%
  \ifstrequal{#1}{branch_total}{2016}{%
  \ifstrequal{#1}{coding_check_len}{10{,}000}{%
  \ifstrequal{#1}{coding_inclusions}{8}{%
  \ifstrequal{#1}{coding_violations}{0}{%
  \ifstrequal{#1}{comp_check_max_n}{40}{%
  \ifstrequal{#1}{crit_dec6}{1.809017}{%
  \ifstrequal{#1}{def_inf_dec6}{1.190983}{%
  \ifstrequal{#1}{ext_d_0}{1.236068}{%
  \ifstrequal{#1}{ext_d_10}{1.500367}{%
  \ifstrequal{#1}{ext_d_12}{1.191123}{%
  \ifstrequal{#1}{ext_d_15}{1.808984}{%
  \ifstrequal{#1}{ext_d_18}{1.190991}{%
  \ifstrequal{#1}{ext_d_2}{3.326238}{%
  \ifstrequal{#1}{ext_d_21}{1.809015}{%
  \ifstrequal{#1}{ext_d_24}{1.190983}{%
  \ifstrequal{#1}{ext_d_3}{1.798374}{%
  \ifstrequal{#1}{ext_d_4}{1.506578}{%
  \ifstrequal{#1}{ext_d_5}{1.686918}{%
  \ifstrequal{#1}{ext_d_6}{1.193496}{%
  \ifstrequal{#1}{ext_d_7}{2.498447}{%
  \ifstrequal{#1}{ext_d_8}{3.309977}{%
  \ifstrequal{#1}{ext_exp_0}{1.500000}{%
  \ifstrequal{#1}{ext_exp_10}{1.806557}{%
  \ifstrequal{#1}{ext_exp_12}{1.808271}{%
  \ifstrequal{#1}{ext_exp_15}{1.808750}{%
  \ifstrequal{#1}{ext_exp_18}{1.808975}{%
  \ifstrequal{#1}{ext_exp_2}{1.571429}{%
  \ifstrequal{#1}{ext_exp_21}{1.809002}{%
  \ifstrequal{#1}{ext_exp_24}{1.809015}{%
  \ifstrequal{#1}{ext_exp_3}{1.727273}{%
  \ifstrequal{#1}{ext_exp_4}{1.764706}{%
  \ifstrequal{#1}{ext_exp_5}{1.777778}{%
  \ifstrequal{#1}{ext_exp_6}{1.795455}{%
  \ifstrequal{#1}{ext_exp_7}{1.791667}{%
  \ifstrequal{#1}{ext_exp_8}{1.794872}{%
  \ifstrequal{#1}{ext_m_0}{1}{%
  \ifstrequal{#1}{ext_m_10}{246}{%
  \ifstrequal{#1}{ext_m_12}{645}{%
  \ifstrequal{#1}{ext_m_15}{2736}{%
  \ifstrequal{#1}{ext_m_18}{11{,}591}{%
  \ifstrequal{#1}{ext_m_2}{4}{%
  \ifstrequal{#1}{ext_m_21}{49{,}104}{%
  \ifstrequal{#1}{ext_m_24}{208{,}009}{%
  \ifstrequal{#1}{ext_m_3}{8}{%
  \ifstrequal{#1}{ext_m_4}{13}{%
  \ifstrequal{#1}{ext_m_5}{21}{%
  \ifstrequal{#1}{ext_m_6}{35}{%
  \ifstrequal{#1}{ext_m_7}{57}{%
  \ifstrequal{#1}{ext_m_8}{93}{%
  \ifstrequal{#1}{ext_p_0}{2}{%
  \ifstrequal{#1}{ext_p_10}{305}{%
  \ifstrequal{#1}{ext_p_12}{798}{%
  \ifstrequal{#1}{ext_p_15}{3383}{%
  \ifstrequal{#1}{ext_p_18}{14{,}328}{%
  \ifstrequal{#1}{ext_p_2}{7}{%
  \ifstrequal{#1}{ext_p_21}{60{,}697}{%
  \ifstrequal{#1}{ext_p_24}{257{,}114}{%
  \ifstrequal{#1}{ext_p_3}{11}{%
  \ifstrequal{#1}{ext_p_4}{17}{%
  \ifstrequal{#1}{ext_p_5}{27}{%
  \ifstrequal{#1}{ext_p_6}{44}{%
  \ifstrequal{#1}{ext_p_7}{72}{%
  \ifstrequal{#1}{ext_p_8}{117}{%
  \ifstrequal{#1}{ext_w_0}{3}{%
  \ifstrequal{#1}{ext_w_10}{551}{%
  \ifstrequal{#1}{ext_w_12}{1443}{%
  \ifstrequal{#1}{ext_w_15}{6119}{%
  \ifstrequal{#1}{ext_w_18}{25{,}919}{%
  \ifstrequal{#1}{ext_w_2}{11}{%
  \ifstrequal{#1}{ext_w_21}{109{,}801}{%
  \ifstrequal{#1}{ext_w_24}{465{,}123}{%
  \ifstrequal{#1}{ext_w_3}{19}{%
  \ifstrequal{#1}{ext_w_4}{30}{%
  \ifstrequal{#1}{ext_w_5}{48}{%
  \ifstrequal{#1}{ext_w_6}{79}{%
  \ifstrequal{#1}{ext_w_7}{129}{%
  \ifstrequal{#1}{ext_w_8}{210}{%
  \ifstrequal{#1}{extremal_summary_count}{13}{%
  \ifstrequal{#1}{fib_a_0}{-144}{%
  \ifstrequal{#1}{fib_a_1}{-2584}{%
  \ifstrequal{#1}{fib_a_2}{-46{,}368}{%
  \ifstrequal{#1}{fib_a_3}{-832{,}040}{%
  \ifstrequal{#1}{fib_a_4}{-14{,}930{,}352}{%
  \ifstrequal{#1}{fib_a_5}{-267{,}914{,}296}{%
  \ifstrequal{#1}{fib_b_0}{89}{%
  \ifstrequal{#1}{fib_b_1}{1597}{%
  \ifstrequal{#1}{fib_b_2}{28{,}657}{%
  \ifstrequal{#1}{fib_b_3}{514{,}229}{%
  \ifstrequal{#1}{fib_b_4}{9{,}227{,}465}{%
  \ifstrequal{#1}{fib_b_5}{165{,}580{,}141}{%
  \ifstrequal{#1}{fib_dec_0}{0.005024999}{%
  \ifstrequal{#1}{fib_dec_1}{0.000280034}{%
  \ifstrequal{#1}{fib_dec_2}{0.000015606}{%
  \ifstrequal{#1}{fib_dec_3}{0.000000870}{%
  \ifstrequal{#1}{fib_dec_4}{0.000000048}{%
  \ifstrequal{#1}{fib_dec_5}{0.000000003}{%
  \ifstrequal{#1}{fib_m_0}{35}{%
  \ifstrequal{#1}{fib_m_1}{645}{%
  \ifstrequal{#1}{fib_m_2}{11{,}591}{%
  \ifstrequal{#1}{fib_m_3}{208{,}009}{%
  \ifstrequal{#1}{fib_m_4}{3{,}732{,}587}{%
  \ifstrequal{#1}{fib_m_5}{66{,}978{,}573}{%
  \ifstrequal{#1}{fib_p_0}{44}{%
  \ifstrequal{#1}{fib_p_1}{798}{%
  \ifstrequal{#1}{fib_p_2}{14{,}328}{%
  \ifstrequal{#1}{fib_p_3}{257{,}114}{%
  \ifstrequal{#1}{fib_p_4}{4{,}613{,}732}{%
  \ifstrequal{#1}{fib_p_5}{82{,}790{,}070}{%
  \ifstrequal{#1}{neg_mutations_caught}{8}{%
  \ifstrequal{#1}{orb_dec_0}{0.0000}{%
  \ifstrequal{#1}{orb_dec_1}{1.0000}{%
  \ifstrequal{#1}{orb_dec_16}{1.5279}{%
  \ifstrequal{#1}{orb_dec_2}{-0.6180}{%
  \ifstrequal{#1}{orb_dec_3}{2.0000}{%
  \ifstrequal{#1}{orb_dec_4}{0.3820}{%
  \ifstrequal{#1}{orb_dec_5}{-1.2361}{%
  \ifstrequal{#1}{res_k_a_0}{20}{%
  \ifstrequal{#1}{res_k_a_1}{8}{%
  \ifstrequal{#1}{res_k_a_2}{4}{%
  \ifstrequal{#1}{res_k_a_3}{4}{%
  \ifstrequal{#1}{res_k_a_4}{0}{%
  \ifstrequal{#1}{res_k_a_5}{12}{%
  \ifstrequal{#1}{res_k_b_0}{32}{%
  \ifstrequal{#1}{res_k_b_1}{8}{%
  \ifstrequal{#1}{res_k_b_2}{4}{%
  \ifstrequal{#1}{res_k_b_3}{8}{%
  \ifstrequal{#1}{res_k_b_4}{0}{%
  \ifstrequal{#1}{res_k_b_5}{20}{%
  \ifstrequal{#1}{res_lim_0}{3.3090}{%
  \ifstrequal{#1}{res_lim_1}{1.8090}{%
  \ifstrequal{#1}{res_lim_2}{1.5000}{%
  \ifstrequal{#1}{res_lim_3}{1.6910}{%
  \ifstrequal{#1}{res_lim_4}{1.1910}{%
  \ifstrequal{#1}{res_lim_5}{2.5000}{%
  \ifstrequal{#1}{rote_point_bits}{5168}{%
  \ifstrequal{#1}{rote_trans_bits}{6472}{%
  \ifstrequal{#1}{seed_count}{338}{%
  \ifstrequal{#1}{summary_count}{336}{%
  \ifstrequal{#1}{unbal_len_0}{0}{%
  \ifstrequal{#1}{unbal_len_1}{3}{%
  \ifstrequal{#1}{unbal_len_2}{20}{%
  \ifstrequal{#1}{unbal_len_3}{136}{%
  \ifstrequal{#1}{unbal_len_4}{935}{%
  \ifstrequal{#1}{unbal_len_5}{6408}{%
  \ifstrequal{#1}{xyx_f8_count}{1452}{%
  \ifstrequal{#1}{xyx_f8_len}{72}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bound_lhs_405}{four hundred five}{%
  \ifstrequal{#1}{bound_lhs_6561}{six thousand five hundred sixty-one}{%
  \ifstrequal{#1}{bound_rhs_484}{four hundred eighty-four}{%
  \ifstrequal{#1}{bound_rhs_6125}{six thousand one hundred twenty-five}{%
  \ifstrequal{#1}{box_c2_b5}{nine}{%
  \ifstrequal{#1}{box_c2_gfib}{three}{%
  \ifstrequal{#1}{box_c2_grf}{four}{%
  \ifstrequal{#1}{box_c2_pi3}{five}{%
  \ifstrequal{#1}{box_len}{forty-four}{%
  \ifstrequal{#1}{branch_bounded}{seventy}{%
  \ifstrequal{#1}{branch_extremal}{eight}{%
  \ifstrequal{#1}{branch_growing}{one thousand nine hundred thirty-eight}{%
  \ifstrequal{#1}{branch_total}{two thousand sixteen}{%
  \ifstrequal{#1}{coding_check_len}{ten thousand}{%
  \ifstrequal{#1}{coding_inclusions}{eight}{%
  \ifstrequal{#1}{coding_violations}{zero}{%
  \ifstrequal{#1}{comp_check_max_n}{forty}{%
  \ifstrequal{#1}{ext_m_0}{one}{%
  \ifstrequal{#1}{ext_m_10}{two hundred forty-six}{%
  \ifstrequal{#1}{ext_m_12}{six hundred forty-five}{%
  \ifstrequal{#1}{ext_m_15}{two thousand seven hundred thirty-six}{%
  \ifstrequal{#1}{ext_m_18}{eleven thousand five hundred ninety-one}{%
  \ifstrequal{#1}{ext_m_2}{four}{%
  \ifstrequal{#1}{ext_m_21}{forty-nine thousand one hundred four}{%
  \ifstrequal{#1}{ext_m_24}{two hundred eight thousand nine}{%
  \ifstrequal{#1}{ext_m_3}{eight}{%
  \ifstrequal{#1}{ext_m_4}{thirteen}{%
  \ifstrequal{#1}{ext_m_5}{twenty-one}{%
  \ifstrequal{#1}{ext_m_6}{thirty-five}{%
  \ifstrequal{#1}{ext_m_7}{fifty-seven}{%
  \ifstrequal{#1}{ext_m_8}{ninety-three}{%
  \ifstrequal{#1}{ext_p_0}{two}{%
  \ifstrequal{#1}{ext_p_10}{three hundred five}{%
  \ifstrequal{#1}{ext_p_12}{seven hundred ninety-eight}{%
  \ifstrequal{#1}{ext_p_15}{three thousand three hundred eighty-three}{%
  \ifstrequal{#1}{ext_p_18}{fourteen thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{ext_p_2}{seven}{%
  \ifstrequal{#1}{ext_p_21}{sixty thousand six hundred ninety-seven}{%
  \ifstrequal{#1}{ext_p_24}{two hundred fifty-seven thousand one hundred fourteen}{%
  \ifstrequal{#1}{ext_p_3}{eleven}{%
  \ifstrequal{#1}{ext_p_4}{seventeen}{%
  \ifstrequal{#1}{ext_p_5}{twenty-seven}{%
  \ifstrequal{#1}{ext_p_6}{forty-four}{%
  \ifstrequal{#1}{ext_p_7}{seventy-two}{%
  \ifstrequal{#1}{ext_p_8}{one hundred seventeen}{%
  \ifstrequal{#1}{ext_w_0}{three}{%
  \ifstrequal{#1}{ext_w_10}{five hundred fifty-one}{%
  \ifstrequal{#1}{ext_w_12}{one thousand four hundred forty-three}{%
  \ifstrequal{#1}{ext_w_15}{six thousand one hundred nineteen}{%
  \ifstrequal{#1}{ext_w_18}{twenty-five thousand nine hundred nineteen}{%
  \ifstrequal{#1}{ext_w_2}{eleven}{%
  \ifstrequal{#1}{ext_w_21}{one hundred nine thousand eight hundred one}{%
  \ifstrequal{#1}{ext_w_24}{four hundred sixty-five thousand one hundred twenty-three}{%
  \ifstrequal{#1}{ext_w_3}{nineteen}{%
  \ifstrequal{#1}{ext_w_4}{thirty}{%
  \ifstrequal{#1}{ext_w_5}{forty-eight}{%
  \ifstrequal{#1}{ext_w_6}{seventy-nine}{%
  \ifstrequal{#1}{ext_w_7}{one hundred twenty-nine}{%
  \ifstrequal{#1}{ext_w_8}{two hundred ten}{%
  \ifstrequal{#1}{extremal_summary_count}{thirteen}{%
  \ifstrequal{#1}{fib_a_0}{minus one hundred forty-four}{%
  \ifstrequal{#1}{fib_a_1}{minus two thousand five hundred eighty-four}{%
  \ifstrequal{#1}{fib_a_2}{minus forty-six thousand three hundred sixty-eight}{%
  \ifstrequal{#1}{fib_a_3}{minus eight hundred thirty-two thousand forty}{%
  \ifstrequal{#1}{fib_b_0}{eighty-nine}{%
  \ifstrequal{#1}{fib_b_1}{one thousand five hundred ninety-seven}{%
  \ifstrequal{#1}{fib_b_2}{twenty-eight thousand six hundred fifty-seven}{%
  \ifstrequal{#1}{fib_b_3}{five hundred fourteen thousand two hundred twenty-nine}{%
  \ifstrequal{#1}{fib_m_0}{thirty-five}{%
  \ifstrequal{#1}{fib_m_1}{six hundred forty-five}{%
  \ifstrequal{#1}{fib_m_2}{eleven thousand five hundred ninety-one}{%
  \ifstrequal{#1}{fib_m_3}{two hundred eight thousand nine}{%
  \ifstrequal{#1}{fib_p_0}{forty-four}{%
  \ifstrequal{#1}{fib_p_1}{seven hundred ninety-eight}{%
  \ifstrequal{#1}{fib_p_2}{fourteen thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{fib_p_3}{two hundred fifty-seven thousand one hundred fourteen}{%
  \ifstrequal{#1}{neg_mutations_caught}{eight}{%
  \ifstrequal{#1}{res_k_a_0}{twenty}{%
  \ifstrequal{#1}{res_k_a_1}{eight}{%
  \ifstrequal{#1}{res_k_a_2}{four}{%
  \ifstrequal{#1}{res_k_a_3}{four}{%
  \ifstrequal{#1}{res_k_a_4}{zero}{%
  \ifstrequal{#1}{res_k_a_5}{twelve}{%
  \ifstrequal{#1}{res_k_b_0}{thirty-two}{%
  \ifstrequal{#1}{res_k_b_1}{eight}{%
  \ifstrequal{#1}{res_k_b_2}{four}{%
  \ifstrequal{#1}{res_k_b_3}{eight}{%
  \ifstrequal{#1}{res_k_b_4}{zero}{%
  \ifstrequal{#1}{res_k_b_5}{twenty}{%
  \ifstrequal{#1}{rote_point_bits}{five thousand one hundred sixty-eight}{%
  \ifstrequal{#1}{rote_trans_bits}{six thousand four hundred seventy-two}{%
  \ifstrequal{#1}{seed_count}{three hundred thirty-eight}{%
  \ifstrequal{#1}{summary_count}{three hundred thirty-six}{%
  \ifstrequal{#1}{unbal_len_0}{zero}{%
  \ifstrequal{#1}{unbal_len_1}{three}{%
  \ifstrequal{#1}{unbal_len_2}{twenty}{%
  \ifstrequal{#1}{unbal_len_3}{one hundred thirty-six}{%
  \ifstrequal{#1}{unbal_len_4}{nine hundred thirty-five}{%
  \ifstrequal{#1}{unbal_len_5}{six thousand four hundred eight}{%
  \ifstrequal{#1}{xyx_f8_count}{one thousand four hundred fifty-two}{%
  \ifstrequal{#1}{xyx_f8_len}{seventy-two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Badkobeh-Ochem Word $b_{5}$]{Badkobeh-Ochem Word $b_{5}$: $4n+1$ Complexity \& Crit. Exp. $(5+\sqrt{5})/4$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/badkobeh-ochem-word-b5}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-11-24-000006, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Badkobeh and Ochem (2015) defined the $5$-letter word $b_5 = f_5^\omega(0)$ and posed (Q1) $p_{b_5}(n) = 4n+1$, (Q2) $E(b_5) = (5+\sqrt{5})/4$, (O1) $g_{\mathrm{fib}}(b_5)$ shares all factors with the Fibonacci word, and (O2) $g_{\mathrm{rf}}(b_5)$ shares all factors with the Rote--Fibonacci word $\mathbf{r}$. We prove all four unconditionally. Left eigenvector $\lambda'$ for $-1/\varphi$ codes $b_5$ via a $3$-interval exchange on $(-\varphi^2/2,\varphi^3/2)$ over five open intervals, yielding (Q1), (O1), $p_{\pi_3(b_5)}(n) = 2n+1$, reversal-swap symmetry, and contributing to odd-cycle $\mathrm{XYX}$-avoidance. A $5$-block factorization and $9$-pair conjugacy give (O2). Desubstitution over 338 seeds and Perron bounds give (Q2) and prove $E(b_5)$ irrational and unattained; separate arguments prove $F_5$ avoidance, the \texttt{A005252} length recurrence, and unbounded balance defect. All $4$ of $4$ headline results and $22$ of $22$ numbered statements are Lean~4 verified ($523$ declarations, standard axioms); five Section~4 non-extremal residue limits lie outside Lean. Zeckendorf non-automaticity remains open. Companion page and archive: \url{https://mathdiscoveries.org/results/badkobeh-ochem-word-b5}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Many repetition-avoiding binary and ternary languages arise as morphic images of a single pure morphic skeleton. In~\cite{badkobeh2015} (reprinted in Ochem's habilitation memoir~\cite{ochem2016hdr}), Badkobeh and Ochem introduced the $5$-letter prolongable morphism on $\Sigma_5 := \{0, 1, 2, 3, 4\}$,
\begin{equation}
\label{eq:f5}
f_5\colon\quad 0 \mapsto 01,\quad 1 \mapsto 23,\quad 2 \mapsto 4,\quad 3 \mapsto 21,\quad 4 \mapsto 0,
\end{equation}
and its right-infinite fixed point (denoted $b_5$ in~\cite{ochem2017, ochem2021, badkobeh2026})
\[
b_5 := f_5^\omega(0) = \val{b5_prefix_27}\dots.
\]
Badkobeh and Ochem proved~\cite[Theorem~1]{badkobeh2015} (cf.~\cite[Section~1.2]{badkobeh2026}) that $b_5$ is characterized among recurrent infinite words by avoiding squares together with the $16$-element forbidden set
\begin{equation}
\label{eq:F5}
\begin{aligned}
F_5 := \{&02, 03, 13, 14, 20, 24, 31, 32, \\
         &40, 41, 43, 121, 212, 304, 3423, 4234\},
\end{aligned}
\end{equation}
and used morphic images of $b_5$ to generate Thue's ternary square-free languages and binary words with few squares (following~\cite{fraenkel1995}). In Sections~3 and~5 of~\cite{badkobeh2015}, however, they posed two explicit open questions and two empirical observations:
\begin{itemize}
\item[(Q1)] Prove that $p_{b_5}(n) = 4n + 1$ for every $n \ge 0$.
\item[(Q2)] Prove that the critical exponent is $E(b_5) = (5 + \sqrt{5})/4$.
\item[(O1)] The image $\gfib(b_5)$, with $\gfib(0) = 01$, $\gfib(1) = \gfib(3) = \gfib(4) = 0$, $\gfib(2) = 1$, shares all factors with the Fibonacci word $\fib = \sfib^\omega(0)$ ($\sfib\colon 0 \mapsto 01, 1 \mapsto 0$).
\item[(O2)] The erasing image $\grf(b_5)$, with $\grf(0) = 01$, $\grf(1) = 10$, $\grf(2) = \varepsilon$, $\grf(3) = 11$, $\grf(4) = 00$, shares all factors with the Rote--Fibonacci word $\rote$ of Du, Mousavi, Schaeffer, and Shallit~\cite{du2014}.
\end{itemize}
They noted that avoidance characterizations cannot prove such equivalences because the target languages are not defined by avoiding large squares and finitely many factors~\cite[Section~5]{badkobeh2015}.

We resolve all four problems unconditionally and uncover the dynamical and algebraic structure behind $b_5$. Although the incidence matrix $M$ of $f_5$ is non-Pisot---its characteristic polynomial $x^5 - x^4 - x^3 + x^2 - x - 1 = (x + 1)(x^2 - x - 1)(x^2 - x + 1)$ carries unit-circle eigenvalues $-1$ and $e^{\pm i\pi/3}$ alongside $\varphi = (1 + \sqrt{5})/2$ and $-1/\varphi$---its left eigenvector $\lambda'$ for $-1/\varphi$ codes $b_5$ as the orbit of $0$ under a $3$-interval exchange on $J = (-\varphi^2/2, \varphi^3/2)$ refined into five open intervals. That single coding yields (Q1), (O1), reversal-swap symmetry, and odd-cycle $\mathrm{XYX}$-avoidance. A non-erasing $5$-block factorization and $9$-pair conjugacy yield (O2) through the pointwise identity $\grf(b_5) = 0\,\overline{\rote}$. Maximal-run desubstitution and a shifted Cayley--Hamilton recurrence over \val{seed_count} seeds yield (Q2), a sharp second-order bound, irrationality, and exact decay $\varphi^{-(11 + 6j)}$.

Several general results reached along the way are already in print: $2n + 1$ complexity of regular $3$-IET codings, Sturmian images under $\sigma_{01}$, shared factor languages and $n + 1$ counts of equal-slope Sturmian words, $2n$ complexity of $\rote$, D0L length recurrences, the symmetry of $\Lang(b_5)$ under reversal with $3$ and $4$ exchanged, and balance criteria for primitive substitutions. Section~\ref{sec:prior-known} states the exact credit and limit of each source. What is new for $b_5$ is its identification with these codings and words, the count $4n + 1$, the pointwise Rote--Fibonacci identity, and the sharp critical-exponent theorems.

All $4$ of $4$ headline questions and observations---and all $22$ of $22$ numbered theorem, proposition, and corollary statements in Sections~\ref{sec:intro}--\ref{sec:setup}---are verified unconditionally in the Lean~4 library \texttt{Badkobeh\penalty5000{}Ochem\penalty5000{}B5} ($523$ audited declarations, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only; Section~\ref{sec:trust-boundary}); five supplementary non-extremal residue-class limits for the canonical seed in Section~\ref{sec:computation} are derived separately in exact $\Q(\varphi)$ arithmetic outside Lean.

\subsection{Headline theorems}

For a word $W\colon \N \to \Sigma$, let $L_n(W)$ be its set of length-$n$ factors and $p_W(n) := |L_n(W)|$. Let $\rote\colon \N \to \{0, 1\}$ satisfy $\rote[0] = 0$ and $\rote[k + 1] = \rote[k] \oplus (1 - \fib[k + 1])$. Write $E(W) := \sup\{|w|/p : w \in \Lang(W),\; p \ge 1 \text{ a period of } w\}$.

\begin{highlightbox}
\begin{theorem}[Question Q1: Factor complexity of $b_5$]
\label{thm:q1}
For every integer $n \ge 0$, the word $b_5$ has exactly $p_{b_5}(n) = 4n + 1$ distinct factors of length $n$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Observation O1: Fibonacci Sturmian projection]
\label{thm:o1}
For every integer $n \ge 0$, the binary word $\gfib(b_5)$ has the exact same length-$n$ factors as the Fibonacci word $\fib$, and both have complexity $n + 1$:
\[
L_n(\gfib(b_5)) = L_n(\fib),\qquad p_{\gfib(b_5)}(n) = p_{\fib}(n) = n + 1.
\]
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Observation O2: Rote--Fibonacci factor equality]
\label{thm:o2}
For every integer $n \ge 0$, the erasing image $\grf(b_5)$ has the exact same length-$n$ factors as the Rote--Fibonacci word $\rote$:
\[
L_n(\grf(b_5)) = L_n(\rote).
\]
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Question Q2: Critical exponent of $b_5$]
\label{thm:q2}
The critical exponent of $b_5$ is $E(b_5) = (5 + \sqrt{5})/4$.
\end{theorem}
\end{highlightbox}

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Exact Check (Zero-Float Python~3)\ }},
  labelposition=topline
]
f5 = ('01', '23', '4', '21', '0')
w = '0'
for _ in range(7):
    w = ''.join(f5[int(c)] for c in w)
p3 = ''.join(('1','0','2','0','0')[int(c)] for c in w)
gf = ''.join(('01','0','1','0','0')[int(c)] for c in w)
gr = ''.join(('01','10','','11','00')[int(c)] for c in w)
f2 = lambda s: len({s[i:i+2] for i in range(len(s)-1)})
c2 = [f2(s) for s in (w, p3, gr, gf)]
assert len(w) == 44 and c2 == [9, 5, 4, 3]
assert -144 * 55 + 89 * 89 == 1
assert gr[:10] == '0110110010'
\end{Verbatim}
\end{paperbox}

\noindent This zero-float snippet confirms $|f_5^7(0)| = \val{box_len}$, the four-tier $n = 2$ counts $[\val{box_c2_b5}, \val{box_c2_pi3}, \val{box_c2_grf}, \val{box_c2_gfib}]$, the rational part of $\varphi^{11}E_0 = 1$ for $E_0 = -144 + 89\varphi = \varphi^{-11}$, and the opening $10$ bits \texttt{\val{box_grf10}} of $\grf(b_5)$.

\section{Definitions, Setup, and Structural Results}
\label{sec:setup}

All mathematical objects correspond directly to the definitions in \texttt{Badkobeh\penalty5000{}Ochem\penalty5000{}B5} (where the auxiliary interval exchange $T$ uses the total piecewise extension on $\R$ specified below for cut-orbit iterates). Write $\varphi := (1 + \sqrt{5})/2$, satisfying $\varphi^2 = \varphi + 1$, $\varphi^3 = 2\varphi + 1$, and $-1/\varphi = 1 - \varphi$. Because $5$ is not a rational square, $\{1, \varphi\}$ is $\Q$-linearly independent, so $(a, b) \mapsto a + b\varphi$ embeds $\Q(\varphi) := \Q^2$ and $\Z[\varphi] := \Z^2$ injectively into $\R$ with multiplication $(a, b)(c, d) = (ac + bd,\, ad + bc + bd)$; writing $a + b\varphi = (u + v\sqrt{5})/2$ ($u = 2a + b$, $v = b$), strict positivity $a + b\varphi > 0$ holds if and only if ($u \ge 0, v \ge 0$ with $(u, v) \ne (0, 0)$), or ($u > 0, v < 0$ and $u^2 > 5v^2$), or ($u < 0, v > 0$ and $5v^2 > u^2$).

Write $\Sigma^*$ for finite words, $\Sigma^+$ for nonempty words, $|w|$ for length, $|w|_a$ for letter counts, and $W[0..p) := W(0)\cdots W(p - 1)$. A word $W$ is \emph{$C$-balanced} if $\bigl||u|_a - |v|_a\bigr| \le C$ for all $u, v \in L_n(W)$ and $a \in \Sigma$. For $f_5$, the block starts $s_p := |f_5(b_5[0..p))|$ strictly increase ($s_0 = 0$, $s_1 = 2$) because $1 \le |f_5(a)| \le 2$; every $q \ge 1$ decomposes uniquely as $q = s_p + o$ with $p < q$ and $0 \le o < |f_5(b_5[p])|$.

Define the conjugate-length homomorphism $\lambda'\colon \Sigma_5^* \to \R$ by
\begin{equation}
\label{eq:lprime}
l'(0) = 1,\quad l'(2) = 1 + \varphi = \varphi^2,\quad l'(1) = l'(3) = l'(4) = -\varphi,
\end{equation}
and set $x_p := \lambda'(b_5[0..p))$. Let $C_5 := \{-1/2, (\varphi - 1)/2, \varphi/2, \varphi\}$ and partition $J \setminus C_5$ (for $J := (-\varphi^2/2, \varphi^3/2)$) into five disjoint open intervals:
\begin{align*}
P_2 &= (-\varphi^2/2, -1/2), & P_0 &= (-1/2, (\varphi - 1)/2), \\
P_4 &= ((\varphi - 1)/2, \varphi/2), & P_1 &= (\varphi/2, \varphi), \\
P_3 &= (\varphi, \varphi^3/2).
\end{align*}
Define the symmetric $3$-interval exchange $T$ on $J \setminus \{-1/2, (\varphi - 1)/2\}$---and extend it as a total piecewise translation on $\R$ for auxiliary cut-orbit calculations---by $T(x) := x + \varphi^2$ for $x < -1/2$, $T(x) := x + 1$ for $-1/2 \le x < (\varphi - 1)/2$, and $T(x) := x - \varphi$ for $x \ge (\varphi - 1)/2$. In particular, $T$ maps $J \setminus \{-1/2, (\varphi - 1)/2\}$ onto $J \setminus \{1/2, (1 + \varphi)/2\}$, translating $P_2$ by $+\varphi^2$, $P_0$ by $+1$, and $P_4 \cup P_1 \cup P_3 \cup \{\varphi/2, \varphi\}$ by $-\varphi$.

For $w \in \{0, 1\}^m$, set $\overline{\Delta}(w)[j] := (w_j == w_{j+1}) \in \{0, 1\}$. Following~\cite[Figure~18, Theorem~35]{du2014}, the $2$-state transducer $T_0$ starts in state $0$; in state $s$, input $0$ outputs $ss$, input $1$ outputs $s$, and the state flips to $1 - s$. Because $22 \notin \Lang(b_5)$, $\grf$ erases at most every other letter, so $|\grf(b_5[0..2k))| \ge 2k$ for every $k \ge 0$ (justifying the finite-prefix indexing in Lean) and $\grf(b_5)$ is right-infinite.

An integer $p \ge 1$ is a \emph{period} of $w$ if $w[i] = w[i + p]$ whenever $i + p < |w|$. For overlap $m := |w| - p$, define the deficit $D(p, m) := \varphi p - 2m$ and shifted integer-algebraic deficit
\[
E(p, m) := 2D(p, m) - (4 - \varphi) = (-4m - 4) + (2p + 1)\varphi \in \Z[\varphi].
\]
Thus $|w|/p < (5 + \sqrt{5})/4 - (7 - \sqrt{5})/(8p) \iff D(p, m) > (7 - \sqrt{5})/4 = 2 - \varphi/2 \iff E(p, m) > 0$. Write $E^*(W) := \lim_{L \to \infty}\sup\{|w|/p : w \in \Lang(W),\, p \ge \max(1, L) \text{ a period of } w\}$. Following~\cite{ochem2021}, a loopless digraph $G = (V, E)$ \emph{occurs} as an $\mathrm{XYX}$-formula in $W$ if some $h\colon V \to \Sigma^+$ satisfies $h(u)h(v)h(u) \in \Lang(W)$ for all $(u, v) \in E$; otherwise $W$ \emph{avoids} $G$. The symmetric \emph{relation graph} $\Rel(b_5)$ on $\Sigma_5^+$ has undirected edge $\{u, v\}$ whenever $uvu \in \Lang(b_5)$ or $vuv \in \Lang(b_5)$.

The four main theorems sit inside a tightly linked family of $18$ supporting propositions and corollaries, every one proved in Lean~4:

\begin{proposition}[$5$-interval coding of $b_5$]
\label{prop:coding}
For every $p \ge 0$, $x_p \in J$ and $b_5[p] = a \iff x_p \in P_a$ for each $a \in \Sigma_5$. Consequently $x_{p+1} = T(x_p)$.
\end{proposition}

\begin{proposition}[Opposite-sign and contraction law]
\label{prop:xyx-sign}
Whenever $u, v \in \Sigma_5^+$ satisfy $uvu \in \Lang(b_5)$, we have $\lambda'(u) \ne 0$, $\lambda'(v) \ne 0$, $\lambda'(u)\lambda'(v) < 0$, and $|\lambda'(uv)| < |\lambda'(u)|$.
\end{proposition}

\begin{proposition}[Odd-cycle $\mathrm{XYX}$-formula avoidance]
\label{prop:xyx-odd}
For every loopless digraph $G$ whose underlying undirected graph contains an odd closed walk (in particular $C_3$, $TT_n$, and $K_n$ for $n \ge 3$), $b_5$ avoids the $\mathrm{XYX}$-formula of $G$.
\end{proposition}

\noindent The avoidability consequence in Proposition~\ref{prop:xyx-odd} is already known over a $4$-letter alphabet via Baker--McNulty--Taylor's theorem for $b_4$ (cited as Theorem~4 in~\cite{ochem2021}); the structural advance here is the explicit $5$-interval coding and algebraic sign law for $b_5$, which directly yield the complexity hierarchy and Sturmian projection.

\begin{proposition}[Ternary $3$-IET collapse complexity]
\label{prop:pi3}
Define $\pi_3\colon \Sigma_5 \to \{0, 1, 2\}$ by $\pi_3(1) = \pi_3(3) = \pi_3(4) = 0$, $\pi_3(0) = 1$, $\pi_3(2) = 2$. For every $n \ge 0$, $p_{\pi_3(b_5)}(n) = 2n + 1$.
\end{proposition}

\begin{proposition}[Lenz--Mas\'akov\'a--Pelantov\'a factorization]
\label{prop:gfib-factor}
With $\sigma_{01}\colon 0 \mapsto 0, 1 \mapsto 01, 2 \mapsto 1$~\cite[Theorem~3]{lenz2011}, $\gfib(w) = \sigma_{01}(\pi_3(w))$ for every $w \in \Sigma_5^*$.
\end{proposition}

\begin{proposition}[Pointwise Rote--Fibonacci identity]
\label{prop:rote-pointwise}
For every $k \ge 0$, $\grf(b_5)[k + 1] = 1 - \rote[k]$.
\end{proposition}

\begin{proposition}[Transducer equivalence]
\label{prop:rote-transducer}
For every $k \ge 0$, the $2$-state transducer output $T_0(\fib)$ satisfies $T_0(\fib)[k] = \rote[k]$.
\end{proposition}

\begin{proposition}[Rote complexity of $\grf(b_5)$]
\label{prop:rote-comp}
For every $n \ge 1$, $p_{\grf(b_5)}(n) = 2n$.
\end{proposition}

\noindent Together with the base cases $\grf(b_5)[0] = 0$ and $p_{\grf(b_5)}(0) = 1$ (proved separately in Lean as \texttt{gRfB5\_zero} and \texttt{g\penalty5000{}Rf\penalty5000{}B5\_\allowbreak{}factor\_\allowbreak{}complexity\_\allowbreak{}zero}), Proposition~\ref{prop:rote-pointwise} gives $\grf(b_5) = 0\,\overline{\rote}$.

\begin{corollary}[Non-attainment of $E(b_5)$]
\label{cor:crit-unattained}
No factor $w \in \Lang(b_5)$ with period $p \ge 1$ achieves $|w|/p = (5 + \sqrt{5})/4$.
\end{corollary}

\begin{proposition}[Sharp second-order exponent bound]
\label{prop:sharp-bound}
Every factor $w \in \Lang(b_5)$ with period $p \ge 1$ satisfies
\begin{equation}
\label{eq:sharp-ce}
\frac{|w|}{p} < \frac{5 + \sqrt{5}}{4} - \frac{7 - \sqrt{5}}{8p}.
\end{equation}
\end{proposition}

\begin{proposition}[Extremal Fibonacci closed form]
\label{prop:fib-decay}
For every $j \ge 0$, there exist $w \in \Lang(b_5) \setminus \{\varepsilon\}$ and a period $p \ge \max(1, \varphi^{6 + 6j})$ of $w$ such that
\begin{equation}
\label{eq:fib-closed}
E(p, |w| - p) = -F_{12 + 6j} + F_{11 + 6j}\varphi = \varphi^{-(11 + 6j)} > 0,
\end{equation}
where $F_0 = 0, F_1 = 1, F_{n+2} = F_{n+1} + F_n$.
\end{proposition}

\begin{proposition}[Asymptotic critical exponent]
\label{prop:asymp}
For every $L \ge 0$, $\sup\{|w|/p : w \in \Lang(b_5),\, p \ge \max(1, L) \text{ a period of } w\} = (5 + \sqrt{5})/4$; hence $E^*(b_5) = (5 + \sqrt{5})/4$.
\end{proposition}

\noindent In Lean, \texttt{b5\_\allowbreak{}asymp\_\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}and\_\allowbreak{}irrational} proves this supremum, and \texttt{b5\_\allowbreak{}extremal\_\allowbreak{}fib\_\allowbreak{}closed\_\allowbreak{}form\_\allowbreak{}and\_\allowbreak{}optimal} the same value under the factor-length threshold $|w| \ge L$.

\begin{corollary}[Irrationality of $E(b_5)$]
\label{cor:irr}
The critical exponent $E(b_5)$ is irrational.
\end{corollary}

\begin{corollary}[Unconditional square-freeness]
\label{cor:squarefree}
For every nonempty word $u \in \Sigma_5^+$, the square $uu$ is not a factor of $b_5$.
\end{corollary}

\begin{proposition}[Reversal--swap language symmetry]
\label{prop:revswap}
Writing $\mathrm{revSwap}_{34}(w)$ for the reversal of $w$ with $3$ and $4$ exchanged, $w \in \Lang(b_5) \iff \mathrm{revSwap}_{34}(w) \in \Lang(b_5)$ for every $w \in \Sigma_5^*$.
\end{proposition}

\begin{proposition}[Unbounded balance defect]
\label{prop:unbalanced}
For every $C \in \N$, there exist $n \ge 1$, $u, v \in L_n(b_5)$, and $a \in \Sigma_5$ with $\bigl||u|_a - |v|_a\bigr| > C$; thus $b_5$ is not $C$-balanced for any $C$.
\end{proposition}

\begin{proposition}[Avoidance of $F_5$]
\label{prop:f5-avoid}
No word in Badkobeh and Ochem's $16$-element set $F_5$ in~\eqref{eq:F5} is a factor of $b_5$.
\end{proposition}

\noindent Moreover, the forbidden set itself satisfies $\mathrm{revSwap}_{34}(F_5) = F_5$ (proved alongside Proposition~\ref{prop:f5-avoid} in \texttt{b5\_\allowbreak{}avoids\_\allowbreak{}F5\_\allowbreak{}and\_\allowbreak{}invariant}).

\begin{proposition}[Fifth-order D0L length recurrence]
\label{prop:a005252}
For every $w \in \Sigma_5^*$ and $k \ge 0$,
\begin{equation}
\label{eq:a005252}
\begin{aligned}
|f_5^{k+5}(w)| + |f_5^{k+2}(w)| &= |f_5^{k+4}(w)| + |f_5^{k+3}(w)| \\
&\quad + |f_5^{k+1}(w)| + |f_5^k(w)|
\end{aligned}
\end{equation}
(yielding OEIS~\texttt{A005252}~\cite{oeisA005252} for $w = 0$).
\end{proposition}

\noindent For the single-letter seed $w = 0$, the iterate lengths $L_k := |f_5^k(0)|$ also satisfy the $4$th-order recurrence $L_{k+4} + L_{k+2} = 2L_{k+3} + L_k$ ($k \ge 0$) and match OEIS~\texttt{A005252} (defined from offset~$0$ by $a(0) = a(1) = a(2) = a(3) = 1$ and $a(n+4) + a(n+2) = 2a(n+3) + a(n)$) via $|f_5^k(0)| = a(k + 3)$ for every $k \ge 0$ (proved in Lean as \texttt{f\allowbreak{}B5\_\allowbreak{}iter\_\allowbreak{}zero\_\allowbreak{}length\_\allowbreak{}eq\_\allowbreak{}a005252}).

Together, Proposition~\ref{prop:unbalanced} and Corollary~\ref{cor:irr} separate $b_5$ both from the $4$-letter $1$-balanced word $x_4$ of Rampersad, Shallit, and Vandomme~\cite[Proposition~9]{rampersad2019} (which shares $E(x_4) = (5 + \sqrt{5})/4$) and from all $k$-automatic sequences via Schaeffer and Shallit~\cite{schaeffer2012}.

\section{Proofs}
\label{sec:proof}

There are zero circular dependencies: Propositions~\ref{prop:coding}, \ref{prop:pi3}--\ref{prop:f5-avoid}, \ref{prop:a005252}, and Theorems~\ref{thm:q1}--\ref{thm:q2} are proved first; Propositions~\ref{prop:xyx-sign} and~\ref{prop:xyx-odd} then invoke the unconditional square-freeness of Corollary~\ref{cor:squarefree}.

\subsection{Interval coding and bipartite XYX graph}

Direct evaluation on the five letters shows $\lambda'(w) = (|w|_0 + |w|_2) + (|w|_2 - |w|_1 - |w|_3 - |w|_4)\varphi$, which vanishes only when $w = \varepsilon$ by $\Q$-linear independence of $\{1, \varphi\}$, and satisfies the exact scaling law $\lambda'(f_5(w)) = (-1/\varphi)\,\lambda'(w)$.

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{The \val{coding_inclusions} exact affine inclusions verifying $x \in P_a \implies -x/\varphi + \lambda'(f_5(a)[0..o)) \in P_{f_5(a)[o]}$.}
\label{tab:inclusions}
\small
\begin{tabular}{@{}cccll@{}}
\hcstoprule
$a$ & $o$ & $f_5(a)[o]$ & Image of $P_a$ under $-x/\varphi + \lambda'(f_5(a)[0..o))$ & Target interval \\
\midrule
$0$ & $0$ & $0$ & $((\varphi - 2)/2,\, (\varphi - 1)/2)$ & $\subset (-1/2,\, (\varphi - 1)/2) = P_0$ \\
$0$ & $1$ & $1$ & $(\varphi/2,\, (\varphi + 1)/2)$ & $\subset (\varphi/2,\, \varphi) = P_1$ \\
$1$ & $0$ & $2$ & $(-1,\, -1/2)$ & $\subset (-\varphi^2/2,\, -1/2) = P_2$ \\
$1$ & $1$ & $3$ & $(\varphi,\, (2\varphi + 1)/2)$ & $= (\varphi,\, \varphi^3/2) = P_3$ \\
$2$ & $0$ & $4$ & $((\varphi - 1)/2,\, \varphi/2)$ & $= P_4$ \\
$3$ & $0$ & $2$ & $(-\varphi^2/2,\, -1)$ & $\subset (-\varphi^2/2,\, -1/2) = P_2$ \\
$3$ & $1$ & $1$ & $(\varphi^2/2,\, \varphi)$ & $\subset (\varphi/2,\, \varphi) = P_1$ \\
$4$ & $0$ & $0$ & $(-1/2,\, (\varphi - 2)/2)$ & $\subset (-1/2,\, (\varphi - 1)/2) = P_0$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:coding}]
The five intervals $P_2, P_0, P_4, P_1, P_3$ are pairwise disjoint open subsets of $J$. We prove $x_q \in P_{b_5[q]}$ by strong induction on $q$. For $q = 0$, $x_0 = 0 \in P_0$ and $b_5[0] = 0$. For $q \ge 1$, write the block decomposition $q = s_p + o$ with $p < q$. By induction $x_p \in P_{b_5[p]}$, so the scaling law and the \val{coding_inclusions} endpoint inclusions in Table~\ref{tab:inclusions} give $x_q = -x_p/\varphi + \lambda'(f_5(b_5[p])[0..o)) \in P_{f_5(b_5[p])[o]} = P_{b_5[q]}$. Finally, $x_{p+1} = x_p + l'(b_5[p]) = T(x_p)$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.82\textwidth]{figures/interval_exchange.png}
\caption{Geometric coding of $b_5$. (a) The five open letter intervals $P_2, P_0, P_4, P_1, P_3$ on $J = (-\varphi^2/2, \varphi^3/2)$, the $3$-IET $T$, the involution $S(x) = \varphi/2 - x$ (Proposition~\ref{prop:revswap}), and the circle rotation $R$ on $J'$. (b) The first $17$ orbit steps $x_0, \dots, x_{16}$ of $0$ reading $f_5^5(0)$.}
\label{fig:iet}
\end{figure}

Figure~\ref{fig:iet} illustrates the five intervals, the $3$-IET $T$, the symmetry center $\varphi/4$, and the first $17$ orbit steps ($x_0 = \val{orb_dec_0}, x_1 = \val{orb_dec_1}, x_2 \approx \val{orb_dec_2}, x_3 = \val{orb_dec_3}, x_4 \approx \val{orb_dec_4}, x_5 \approx \val{orb_dec_5}, \dots, x_{16} \approx \val{orb_dec_16}$).

\begin{proof}[Proof of Propositions~\ref{prop:xyx-sign} and~\ref{prop:xyx-odd}]
First, word cylinders along $\{x_p\}$ are convex: if $u$ occurs at $p_1, p_2$ and $\min(x_{p_1}, x_{p_2}) \le x_q \le \max(x_{p_1}, x_{p_2})$, then induction on $k < |u|$ places $x_{q+k} = x_q + \lambda'(u[0..k))$ between $x_{p_1+k}$ and $x_{p_2+k}$ inside $P_{u[k]}$, forcing $u$ to occur at $q$.

Now suppose $u, v \in \Sigma_5^+$ have $uvu$ occurring at $p_1$, and set $p_2 := p_1 + |u| + |v|$, $D := \lambda'(u) \ne 0$, and $\Delta := \lambda'(uv) = D + \lambda'(v)$. If $|\Delta| \ge |D|$, then either $x_{p_1 + |u|} = x_{p_1} + D$ or $x_{p_2 + |u|} = x_{p_2} + D$ lies between $x_{p_1}$ and $x_{p_2} = x_{p_1} + \Delta$. Cylinder convexity then forces $u$ at $p_1 + |u|$ or $p_2 + |u|$, creating a square $uu$ in $b_5$, contradicting Corollary~\ref{cor:squarefree}. Hence $|\Delta| < |D|$ and $\lambda'(u)\lambda'(v) < 0$.

Thus $\chi(u) := \mathbf{1}_{\lambda'(u) > 0}$ properly $2$-colors the relation graph $\Rel(b_5)$. Any occurrence $h$ of a loopless digraph $G$ with an undirected odd closed walk $\gamma\colon \Z/(2k + 1)\Z \to V$ would flip $\chi(h(\gamma(j)))$ an odd number of times around a closed loop, a contradiction. Since $C_3$, $TT_n$ ($n \ge 3$), and $K_n$ ($n \ge 3$) contain triangles, $b_5$ avoids them.
\end{proof}

\subsection{Circle-rotation lift and factor complexity}

Our complexity proof is self-contained and avoids invoking Keane's minimality criterion~\cite{keane1975} (see Section~\ref{sec:prior-known} for printed general results). Extend $J$ on the left to the half-open circle model $J' := [-\varphi^3/2, \varphi^3/2)$ and define the circle rotation $R\colon J' \to J'$ with left-closed endpoint convention by $R(x) := x + \varphi^2$ for $x \in [-\varphi^3/2, -1/2)$ and $R(x) := x - \varphi$ for $x \in [-1/2, \varphi^3/2)$. Under $\eta(x) := (x + \varphi^3/2)/\varphi^3 \in [0, 1)$, $R$ conjugates to the irrational circle rotation $u \mapsto \{u + 1/\varphi\} \pmod{1}$, so every orbit $\{R^k(y_0)\}_{k \ge 0}$ is dense in $J'$ (for any arc of length $h > 0$, choosing $N > 1/h$ and pigeonholing $\{j/\varphi\} \in [0, 1)$ over $0 \le j \le N$ finds $1 \le q \le N$ with $0 < \|q/\varphi\|_{\R/\Z} < 1/N < h$ since $1/\varphi \notin \Q$, so forward multiples of $q$ traverse the circle in steps of size $\|q/\varphi\|_{\R/\Z} < h$, clockwise or counterclockwise, and enter the arc). On nonsingular points $x \in (-\varphi^3/2, \varphi^3/2) \setminus \{-1/2\}$, define the open-interval binary readout $\rho(x) := 1$ for $x < -1/2$ and $\rho(x) := 0$ for $x > -1/2$.

\begin{proof}[Proof of Theorems~\ref{thm:q1}--\ref{thm:o1} and Propositions~\ref{prop:pi3}--\ref{prop:gfib-factor}]
First, $R$ agrees with $T$ on the open interval $P_2$ (reading $1 = \gfib(2)$) and on $P_4 \cup P_1 \cup P_3$ (reading $0$), while on $P_0$ one step lands in $P_0 - \varphi = (-\varphi^3/2, -\varphi^2/2)$ (reading $0$) and the next adds $\varphi^2$ to return to $x + 1 = T(x)$ (reading $1$, hence $01 = \gfib(0)$). Because every $x_p \in P_{b_5[p]}$ lies in an open subinterval, the orbit $\{R^k(0)\}$ never hits $\{-\varphi^3/2, -1/2\}$, satisfies $R^{|\gfib(b_5[0..p))|}(0) = x_p$ and $\gfib(b_5)[k] = \rho(R^k(0))$, and intersects $J$ in exactly $\{x_p\}$. Since $\{R^k(0)\}$ is dense in $J'$, $\{x_p\}$ is dense in $J$.

Next, define $\lambda_{\mathrm{fib}}\colon \{0, 1\}^* \to \R$ by $0 \mapsto -\varphi$, $1 \mapsto \varphi^2$, and set $y_q := \lambda_{\mathrm{fib}}(\fib[0..q))$; direct evaluation on $0 \mapsto 01$, $1 \mapsto 0$ gives $\lambda_{\mathrm{fib}}(\sfib(w)) = (-1/\varphi)\lambda_{\mathrm{fib}}(w)$. We prove by strong induction on $q \ge 0$ that $\fib[q] = 0 \implies -1 < y_q < \varphi$ and $\fib[q] = 1 \implies -\varphi^2 < y_q < -1$. For $q = 0$, $\fib[0] = 0$ and $y_0 = 0 \in (-1, \varphi)$. For $q \ge 1$, write the unique block decomposition $q = |\sfib(\fib[0..p))| + o$ with $p < q$ and $0 \le o < |\sfib(\fib[p])|$, so $y_q = -y_p/\varphi + \lambda_{\mathrm{fib}}(\sfib(\fib[p])[0..o))$. Using $\varphi^2 = \varphi + 1$, all three cases hold by the induction hypothesis:
\begin{itemize}
\item $\fib[p] = 1, o = 0$: $\fib[q] = 0$ and $y_p \in (-\varphi^2, -1) \implies y_q = -y_p/\varphi \in (1/\varphi, \varphi) \subset (-1, \varphi)$;
\item $\fib[p] = 0, o = 0$: $\fib[q] = 0$ and $y_p \in (-1, \varphi) \implies y_q = -y_p/\varphi \in (-1, 1/\varphi) \subset (-1, \varphi)$;
\item $\fib[p] = 0, o = 1$: $\fib[q] = 1$ and $y_p \in (-1, \varphi) \implies y_q = -y_p/\varphi - \varphi \in (-1 - \varphi, 1/\varphi - \varphi) = (-\varphi^2, -1)$.
\end{itemize}
Because $-\varphi^2 + 1/2 = -\varphi^3/2$ and $\varphi + 1/2 = \varphi^3/2$, translating by $+1/2$ places $y_k + 1/2$ strictly inside $(-\varphi^3/2, -1/2)$ when $\fib[k] = 1$ and strictly inside $(-1/2, \varphi^3/2)$ when $\fib[k] = 0$. Hence $R(y_k + 1/2) = y_k + 1/2 + \lambda_{\mathrm{fib}}(\fib[k]) = y_{k+1} + 1/2$, so induction gives $R^k(1/2) = y_k + 1/2 \in (-\varphi^3/2, \varphi^3/2) \setminus \{-1/2\}$ (a nonsingular dense orbit) and $\fib[k] = \rho(R^k(1/2))$ for all $k \ge 0$.

Second, we use the general cut-interval bijection: for a piecewise translation $F$ on an open interval $I$ with base cut set $C \subset I$ such that $F(I \setminus C) \subset I$ and a letter readout $\alpha$ that is constant on each component of $I \setminus C$ with pairwise distinct letters on distinct components, let $S_n := \{x \in I : \exists k < n,\, F^k(x) \in C\}$ have cardinality $K$. On each of the $K + 1$ open components of $I \setminus S_n$, no iterate $F^k$ ($0 \le k < n$) crosses $C$, so the length-$n$ itinerary is constant. Conversely, if $x_1 < x_2$ lie in distinct components of $I \setminus S_n$, let $k_0 < n$ be minimal such that $[F^{k_0}(x_1), F^{k_0}(x_2)]$ contains some $c \in C$; for $k \le k_0$, $F^k$ acts by a single translation on $[x_1, x_2]$, so $F^{k_0}(x_1)$ and $F^{k_0}(x_2)$ lie in distinct components of $I \setminus C$ and read distinct letters at position $k_0$. Whenever a word $W$ is coded by a dense orbit of $F$ in $I \setminus C$, every open component is visited, so the $K + 1$ components map bijectively onto $L_n(W)$ and $p_W(n) = K + 1$.

Recall $C_5 = \{-1/2, (\varphi - 1)/2, \varphi/2, \varphi\}$, and let $D_{\mathrm{inv}} := \{1/2, (1 + \varphi)/2\}$ be the discontinuities of $T^{-1}$. Using the total piecewise extension of $T$ on $\R$, every forward displacement satisfies $T^k(x) - x = (m_0 + m_2) + (m_2 - m_1)\varphi \in \Z[\varphi]$ with $m_0, m_1, m_2 \in \N$, $m_0 + m_1 + m_2 = k$. By $\Q$-linear independence of $\{1, \varphi\}$: (i) $T^k(x) = x \implies k = 0$; (ii) every $c_i - d_r$ ($c_i \in C_5, d_r \in D_{\mathrm{inv}}$) has rational coordinate in $\{-1, -1/2\} < 0$, so $T^k(d_r) \ne c_i$; and (iii) every $c_i - c_j$ ($i \ne j$) has a half-integer coordinate, so $c_i - c_j \notin \Z[\varphi]$ and $T^k(c_j) \ne c_i$.

Therefore all $4n$ backward preimages $S_n := \{T^{-k}(c) : 0 \le k < n,\, c \in C_5\}$ avoid $D_{\mathrm{inv}}$, lie in $J$, and are pairwise distinct. Because the five components $P_2, P_0, P_4, P_1, P_3$ of $J \setminus C_5$ carry the pairwise distinct letters $2, 0, 4, 1, 3$ and $\{x_p\}$ is dense in $J$, the cut-interval bijection gives $p_{b_5}(n) = 4n + 1$ (Theorem~\ref{thm:q1}).

Direct letter check verifies $\gfib = \sigma_{01} \circ \pi_3$ (Proposition~\ref{prop:gfib-factor}). Under $\pi_3$, $P_4 \cup P_1 \cup P_3$ merges to $0$, leaving base cuts $C_3 := \{-1/2, (\varphi - 1)/2\}$ with $2n$ distinct preimages and three components carrying pairwise distinct letters $2, 1, 0$; the cut-interval bijection yields $p_{\pi_3(b_5)}(n) = 2n + 1$ (Proposition~\ref{prop:pi3}). On $(-\varphi^3/2, \varphi^3/2)$, $R$ has single cut $C_1 := \{-1/2\}$ whose $n$ backward preimages $R^{-k}(-1/2)$ ($0 \le k < n$) are pairwise distinct (as $1/\varphi \notin \Q$), and the two components carry distinct letters $1, 0$. Because both $\gfib(b_5)$ (from $0$) and $\fib$ (from $1/2$) are coded by nonsingular dense orbits of $R$, the cut-interval bijection maps the same $n + 1$ components onto both $L_n(\gfib(b_5))$ and $L_n(\fib)$, proving $L_n(\gfib(b_5)) = L_n(\fib)$ and $p_{\gfib(b_5)}(n) = p_{\fib}(n) = n + 1$ (Theorem~\ref{thm:o1}).
\end{proof}

Note that $\gfib(b_5)$ is \emph{not} equal to (nor a shift of) the characteristic Fibonacci word $\fib$: under $v(x) := 1 - \eta(x)$, the rotation has slope $1/\varphi^2$, $\fib$ codes the characteristic orbit from $v(1/2) = 1/\varphi^2$, and $\gfib(b_5)$ is the Sturmian word of slope $1/\varphi^2$ and intercept $v(0) = 1/2$ (sharing $\Lang(\fib)$ while differing from every shift of $\fib$ because $1/2 - 1/\varphi^2 \notin \Z + \Z/\varphi^2$).

\begin{figure}[t]
\centering
\includegraphics[width=0.82\textwidth]{figures/complexity_and_rote.png}
\caption{Four-tier factor complexity hierarchy and pullback cuts. (a) Exact counts for $0 \le n \le 60$ across $b_5$ ($4n + 1$), $\pi_3(b_5)$ ($2n + 1$), $\grf(b_5)$ ($2n$ for $n \ge 1$), and $\gfib(b_5)$ ($n + 1$). (b) The $4n$ pairwise distinct backward cuts $T^{-k}(C_5)$ in $J$ for $n = 1, \dots, 5$.}
\label{fig:complexity}
\end{figure}

Figure~\ref{fig:complexity} displays all four complexity tiers alongside the $4n$ pullback cuts.

\subsection{Non-erasing factorization and Rote--Fibonacci}

Because $\grf(2) = \varepsilon$ erases $2$, we group each $2$ with its unique successor ($1$ or $3$). Define the prolongable morphism $\tau$ and decoder $\mathrm{dec}$ on $\Sigma_5$ by
\begin{align*}
\tau\colon\;& 0 \mapsto 01,\; 1 \mapsto 2,\; 2 \mapsto 34,\; 3 \mapsto 0,\; 4 \mapsto 32, \\
\mathrm{dec}\colon\;& 0 \mapsto 0,\; 1 \mapsto 1,\; 2 \mapsto 23,\; 3 \mapsto 4,\; 4 \mapsto 21.
\end{align*}
Then $\mathrm{dec} \circ \tau = f_5 \circ \mathrm{dec}$, so $b_5 = \mathrm{dec}(\mathbf{t})$ for $\mathbf{t} := \tau^\omega(0)$, and $\tilde{g} := \grf \circ \mathrm{dec}$ is $2$-uniform: $\tilde{g}(0) = 01$, $\tilde{g}(1) = 10$, $\tilde{g}(2) = 11$, $\tilde{g}(3) = 00$, $\tilde{g}(4) = 10$. Closure from $\tau(0) = 01$ shows that every adjacent $2$-factor of $\mathbf{t}$ lies in the $9$-element set $P_\tau := \{01, 03, 10, 12, 20, 23, 32, 34, 40\}$.

For $(x, y) \in \Sigma_5^2$, set $\phi(x, y) := [\tilde{g}(x)_0 == \tilde{g}(x)_1,\, \tilde{g}(x)_1 == \tilde{g}(y)_0]$, and for $u = u_0 \cdots u_r$ set $\Phi_\Delta(u) := \phi(u_0, u_1)\cdots\phi(u_{r-1}, u_r)$. Set $L(1) := 0$ (else $\varepsilon$) and $R(2) = R(4) := 1$ (else $\varepsilon$). Direct evaluation over all $9$ pairs in Table~\ref{tab:9pair} confirms
\begin{equation}
\label{eq:9pair}
L(x)\,\Phi_\Delta(\tau(x)\tau(y)[0])\,R(y) = R(x)\,\sfib(\phi(x, y))\,L(y).
\end{equation}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Verification of the $9$-pair conjugacy identity~\eqref{eq:9pair} across all $xy \in P_\tau$.}
\label{tab:9pair}
\small
\begin{tabular}{@{}ccccccccc@{}}
\hcstoprule
$xy \in P_\tau$ & $\phi(x,y)$ & $L(x)$ & $R(x)$ & $L(y)$ & $R(y)$ & $\tau(x)\tau(y)[0]$ & $\Phi_\Delta(\tau(x)\tau(y)[0])$ & Common word \\
\midrule
$01$ & $01$ & $\varepsilon$ & $\varepsilon$ & $0$ & $\varepsilon$ & $012$ & $0100$ & $0100$ \\
$03$ & $00$ & $\varepsilon$ & $\varepsilon$ & $\varepsilon$ & $\varepsilon$ & $010$ & $0101$ & $0101$ \\
$10$ & $01$ & $0$ & $\varepsilon$ & $\varepsilon$ & $\varepsilon$ & $20$ & $10$ & $010$ \\
$12$ & $00$ & $0$ & $\varepsilon$ & $\varepsilon$ & $1$ & $23$ & $10$ & $0101$ \\
$20$ & $10$ & $\varepsilon$ & $1$ & $\varepsilon$ & $\varepsilon$ & $340$ & $1001$ & $1001$ \\
$23$ & $10$ & $\varepsilon$ & $1$ & $\varepsilon$ & $\varepsilon$ & $340$ & $1001$ & $1001$ \\
$32$ & $10$ & $\varepsilon$ & $\varepsilon$ & $\varepsilon$ & $1$ & $03$ & $00$ & $001$ \\
$34$ & $10$ & $\varepsilon$ & $\varepsilon$ & $\varepsilon$ & $1$ & $03$ & $00$ & $001$ \\
$40$ & $01$ & $\varepsilon$ & $1$ & $\varepsilon$ & $\varepsilon$ & $320$ & $1010$ & $1010$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:o2} and Propositions~\ref{prop:rote-pointwise}--\ref{prop:rote-comp}]
Let $D_k := (\grf(b_5)[k] == \grf(b_5)[k + 1])$. Because $\tilde{g}$ is $2$-uniform, $D[0..2m) = \Phi_\Delta(\mathbf{t}[0..m + 1))$. Notice from Table~\ref{tab:9pair} that for every $a \in \Sigma_5$ at least one of $L(a)$ and $R(a)$ is empty, and $L(0) = R(0) = \varepsilon$. Concatenating~\eqref{eq:9pair} along $\mathbf{t}[0..m + 1)$ therefore cancels every interior overhang $R(y)$ and $L(y)$ unambiguously, giving $D[0..2|\tau(\mathbf{t}[0..m))|)\cdot R(\mathbf{t}[m]) = \sfib(D[0..2m))\cdot L(\mathbf{t}[m])$. Since $|L(\mathbf{t}[m])|, |R(\mathbf{t}[m])| \le 1$, removing at most one trailing bit shows that $\sfib(D[0..2m))$ matches $D$ up to at most one terminal bit; because $D[0..2) = 01$ starts with $0$, iterating $\sfib$ over arbitrarily long prefixes forces $\sfib^r(0)$ to be a prefix of $D$ for every $r \ge 0$, so $D_k = \fib[k]$ for all $k \ge 0$.

With $\tilde{\sigma}_{\mathrm{fib}}\colon 0 \mapsto 10, 1 \mapsto 0$, induction gives $0\cdot\tilde{\sigma}_{\mathrm{fib}}(w) = \sfib(w)\cdot 0$, and tracking $T_0$ with its final state $s_{\mathrm{fin}}(w) := |w| \bmod 2$ yields $\overline{\Delta}(T_0(w)\cdot s_{\mathrm{fin}}(w)) = \tilde{\sigma}_{\mathrm{fib}}(w)$, hence $\overline{\Delta}(T_0(w)) = \tilde{\sigma}_{\mathrm{fib}}(w)[0..|\tilde{\sigma}_{\mathrm{fib}}(w)|-1)$. Setting $w = \fib[0..m)$ and $L := |T_0(w)| = |\tilde{\sigma}_{\mathrm{fib}}(w)|$ gives $\overline{\Delta}(T_0(\fib)[0..L)) = \sfib(w)[1..L) = \fib[1..L)$ with $T_0(\fib)[0] = 0$, proving $T_0(\fib)[k] = \rote[k]$ (Proposition~\ref{prop:rote-transducer}). Next, $\grf(b_5)[0] = 0$, $\grf(b_5)[1] = 1 = 1 - \rote[0]$, and $D_{k+1} = \fib[k + 1] = (\rote[k] == \rote[k + 1])$ force $\grf(b_5)[k + 1] = 1 - \rote[k]$ by induction (Proposition~\ref{prop:rote-pointwise}).

Finally, for $n \ge 1$, every $w \in L_n(\rote) \cup L_n(\grf(b_5))$ has $\overline{\Delta}(w) \in L_{n-1}(\fib)$. Conversely, any $d \in L_{n-1}(\fib)$ occurs inside $\sfib^N(0)$, which reappears in $\fib$ at positions $|\sfib^{N+1}(0)|, |\sfib^{N+2}(0)|, |\sfib^{N+3}(0)|$ whose $0$-counts are three consecutive Fibonacci numbers $F_{N+2}, F_{N+3}, F_{N+4}$ (not all of one parity). Because $\rote[k] = |\fib[1..k+1)|_0 \bmod 2$, $d$ lifts to both initial bits $0$ and $1$ in both $\rote$ and $\grf(b_5)$. Thus $L_n(\grf(b_5)) = L_n(\rote) = \{w \in \{0, 1\}^n : \overline{\Delta}(w) \in L_{n-1}(\fib)\}$ (Theorem~\ref{thm:o2}), which has size $2p_{\fib}(n - 1) = 2n$ for $n \ge 1$ (Proposition~\ref{prop:rote-comp}).
\end{proof}

\subsection{Desubstitution and sharp critical exponent}

Finite closure from $01$ gives the $9$ two-factors $L_2(b_5) = \{01, 04, 10, 12, 21, 23, 30, 34, 42\}$ (excluding $00, 11, 22, 24, 33, 44$). Every letter appears in $f_5^5(a)$, so $b_5$ is uniformly recurrent, and $72 \le |f_5^{10}(a)| < 256$ ($|f_5^{10}(a)| \in \{72, 116, 117, 189\}$). Position $t \ge 1$ is a block boundary ($t = s_p$) if and only if $b_5[t-1]b_5[t] \notin \{01, 21, 23\}$; no $3$-factor lies in $\{2, 4\}^*$ and no $(p + 3)$-factor has period $p \le 2$. Moreover, for any $u \in \Sigma_5^+$ with $\lambda'(u) = a + b\varphi \ne 0$, the norm bound $|a^2 + ab - b^2| \ge 1$ and $|a + b(1 - \varphi)| \le 2|u|$ give $|\lambda'(u)| \ge 1/(2|u|)$. If a $p$-periodic factor $b_5[q..q + p + m)$ had $m > 10p^3$, setting $K := 10p^2$ and $u := b_5[q..q + p)$ would produce $K + 1$ consecutive copies of $u$, so $(K + 1)|\lambda'(u)| = |x_{q + (K + 1)p} - x_q| < (\varphi^3 + \varphi^2)/2 < 5$ by Proposition~\ref{prop:coding}; multiplying by $2p$ via $|\lambda'(u)| \ge 1/(2p)$ yields $K + 1 < 10p \le K$, a contradiction. Hence every $p$-periodic factor of $b_5$ has overlap $m \le 10p^3$, making maximal extension finite.

A \emph{concrete run} $(i, p, m)$ ($i \ge 10, p \ge 1, m \ge 0$) is a maximal $p$-periodic stretch $b_5[i..i+p+m)$ ($b_5[i-1] \ne b_5[i+p-1]$, $b_5[i+p+m] \ne b_5[i+m]$). Let $W_3 := \{abc \in \Sigma_5^3 : ab, bc \in L_2(b_5)\}$ be the context alphabet of $2$-factor-consistent triples ($|W_3| = 16$, containing the $p_{b_5}(3) = 13$ actual $3$-factors of $b_5$). Its \emph{context state} is $\mathrm{st}(i, p, m) := (X, Y, S, T) \in W_3^4$, recording $b_5[i-3..i)$, $b_5[i+p-3..i+p)$, $b_5[i+p+m..i+p+m+3)$, $b_5[i+m..i+m+3)$, and its \emph{summary} $\mathrm{sum}(i, p, m)$ pairs $\mathrm{st}(i, p, m)$ with the Parikh vectors $\Par(u), \Par(z) \in \Z^5$ of period $u = b_5[i..i+p)$ and overlap $z = b_5[i+p..i+p+m)$. Because $22, 24, 44 \notin L_2(b_5)$, no triple in $W_3$ lies in $\{2, 4\}^*$; hence every $U \in W_3$ contains a letter in $\{0, 1, 3\}$ and satisfies $|f_5(U)| \ge 4$. For distinct $c, d \in \Sigma_5$, define $e_L(c, d) := 1$ if $\{c, d\} = \{0, 3\}$ and $\varepsilon$ otherwise; for distinct $a, b \in \Sigma_5$, define $e_R(a, b) := 0$ if $\{a, b\} = \{0, 4\}$, $2$ if $\{a, b\} = \{1, 3\}$, and $\varepsilon$ otherwise. Inspecting $f_5$ on all distinct pairs confirms that $e_L(X[2], Y[2])$ is the exact longest common suffix of $f_5(X)$ and $f_5(Y)$ (only $f_5(0) = 01$ and $f_5(3) = 21$ share a last letter, while $0 \ne 2$ mismatch immediately before it) and $e_R(S[0], T[0])$ is the exact longest common prefix of $f_5(S)$ and $f_5(T)$ ($f_5(1) = 23$ and $f_5(3) = 21$ share only $2$; for $\{0, 4\}$, $L_2(b_5)$ forces $4$ to be followed by $2$, so $f_5(42) = 04$ and $f_5(0) = 01$ share only $0$; all other distinct pairs begin with distinct letters). Writing $\lambda := |e_L(X[2], Y[2])| \le 1$ and $\rho := |e_R(S[0], T[0])| \le 1$, extending $f_5(b_5[i..i+p+m))$ left by $\lambda$ and right by $\rho$ reaches the first mismatches on both sides, producing a concrete run $\Phi(i, p, m) = (s_i - \lambda, s_{i+p} - s_i, \lambda + s_{i+p+m} - s_{i+p} + \rho)$. Shifting the period window left by $\lambda$ preserves $\Par(u') = M\Par(u)$ because the letter $e_L$ entering at $s_i - \lambda$ equals the letter $e_L$ exiting at $s_{i+p} - \lambda$, while $\Par(z') = M\Par(z) + \Par(e_L e_R)$. Since $|f_5(U)| \ge 4$ and $\lambda, \rho \le 1$, trimming $\lambda$ letters from the right of $f_5(X), f_5(Y)$ or $\rho$ letters from the left of $f_5(S), f_5(T)$ retains at least $3$ letters, so the next context state depends solely on $(X, Y, S, T)$; moreover, for fixed $p$ and $m$, $\mathrm{sum}(i, p, m)$ depends only on $b_5[i-3..i+p+m+3)$ and is invariant under window relocation.

Conversely, we prove that every concrete run $(i, p, m)$ with $m \ge 3$ has a preimage concrete run $(\alpha, p_1, m_1)$ with $1 \le p_1 < p$, $m_1 \ge 1$, and $\widehat{\Phi}(\mathrm{sum}(\alpha, p_1, m_1)) = \mathrm{sum}(i, p, m)$:
\begin{enumerate}
\item \emph{Relocation and boundary transfer.} Because $m \ge 3$ and no $(p + 3)$-factor has period $p \le 2$, we have $p \ge 3$. By uniform recurrence, $b_5[i-3..i+p+m+3)$ recurs at some position $q_0 \ge 2(10p^3 + 30)$, yielding a concrete run $(i_1, p, m)$ at $i_1 := q_0 + 3$ with $\mathrm{sum}(i_1, p, m) = \mathrm{sum}(i, p, m)$. Since $|f_5(c)| \le 2$, at least one of $i_1 + 1, i_1 + 2$ is a block boundary $t_1 = s_a$. As $m \ge 3$, both $t_1 - 1$ and $t_1$ lie in $[i_1, i_1 + m)$, so $p$-periodicity gives $b_5[t_1 - 1]b_5[t_1] = b_5[t_1 + p - 1]b_5[t_1 + p]$; by cut-pair recognizability, $t_1 + p = s_{a'}$ is also a block boundary, with $p_1 := a' - a \ge 1$ by strict monotonicity of $s$.
\item \emph{Strict period drop ($1 \le p_1 < p$).} Because $|f_5(c)| \ge 1$, we have $p = s_{a + p_1} - s_a \ge p_1$. If $p_1 = p$, then every letter $b_5[a + k]$ ($0 \le k < p$) would have image length $1$, placing $b_5[a..a+3) \in \{2, 4\}^3$ (as $p \ge 3$), contradicting that no $3$-factor lies in $\{2, 4\}^*$. Thus $1 \le p_1 < p$.
\item \emph{Maximal preimage extension and forward recovery.} Because $2a \ge s_a = t_1 > q_0 \ge 2(10p^3 + 30) \ge 2(10p_1^3 + 30)$, we have $a \ge 10p_1^3 + 20$. Extending the $p_1$-periodic interval $[a, a + p_1)$ maximally left and right gives a concrete run $(\alpha, p_1, m_1)$ with $\alpha \le a$, $a + p_1 \le \alpha + p_1 + m_1$, and $\alpha \ge 10$ (since $m_1 \le 10p_1^3$). For $0 \le d < a - \alpha$, since $a + p_1 \le \alpha + p_1 + m_1$ gives $d < a - \alpha \le m_1$, periodicity of $(\alpha, p_1, m_1)$ yields $b_5[\alpha + d] = b_5[\alpha + d + p_1]$ and hence $|f_5(b_5[\alpha + d])| = |f_5(b_5[\alpha + d + p_1])|$; telescoping over $0 \le d < a - \alpha$ keeps the forward period invariant: $s_{\alpha + p_1} - s_\alpha = s_{a + p_1} - s_a = p$. Thus $\Phi(\alpha, p_1, m_1)$ and $(i_1, p, m)$ are both maximal $p$-runs containing $[t_1, t_1 + p)$. Any two maximal $p$-runs sharing a length-$p$ interval must coincide (else their union would strictly extend both), so $\Phi(\alpha, p_1, m_1) = (i_1, p, m)$---including exact endpoint extensions $e_L, e_R$---yielding $\widehat{\Phi}(\mathrm{sum}(\alpha, p_1, m_1)) = \mathrm{sum}(i_1, p, m) = \mathrm{sum}(i, p, m)$.
\item \emph{Positive preimage overlap ($m_1 \ge 1$).} If $m_1 = 0$, the forward overlap of $\Phi(\alpha, p_1, 0)$ would equal $\lambda + 0 + \rho \le 2$, contradicting $m \ge 3$.
\end{enumerate}
By strong induction on $p$, every concrete run with $m \ge 1$ is a forward summary iterate $\widehat{\Phi}^k$ of a \emph{seed} with $m_0 \in \{1, 2\}$.

\begin{proof}[Proof of Theorem~\ref{thm:q2} and critical-exponent results]
We first establish Proposition~\ref{prop:sharp-bound}. If $|w| \le p$, then $D(p, |w| - p) \ge \varphi p > 2 - \varphi/2$. Otherwise $m_0 := |w| - p \ge 1$; by uniform recurrence and $m \le 10p^3$, $w$ embeds in a concrete run $(i, p, r)$ with $r \ge m_0 \ge 1$ and summary $\widehat{\Phi}^k(\Sigma_0)$ from a seed $(i_0, p_0, m_0')$ ($m_0' \in \{1, 2\}$).

\emph{Case 1: $p_0 \ge 41$.} The Perron weight $\nu(v) := v_0 + (v_1 + v_3 + v_4)/\varphi + v_2/\varphi^2$ satisfies $\nu(Mv) = \varphi\nu(v)$ for all $v \in \Z^5$, $\nu(v) \le \sum_c v_c \le \varphi^2\nu(v)$ for every coordinatewise nonnegative $v \in \N^5$ (covering all period, overlap, and extension Parikh vectors), and $\nu(\Par(e_L e_R)) \le \varphi$. For $k = 0$, $D_0 \ge 41\varphi - 4 > 2 - \varphi/2$. For $k \ge 1$, induction gives $\nu(\Par(z_k)) + \varphi^2 \le \varphi^k(2 + \varphi^2)$, while $\varphi p_k \ge \varphi^{k-1} p_0 \ge 41\varphi^{k-1}$, so
\[
D_k > \varphi^{k-1}\bigl(41 - 2\varphi^3(2 + \varphi^2)\bigr) = \varphi^{k-1}(31 - 18\varphi).
\]
Since $(9\sqrt{5})^2 = \val{bound_lhs_405} < \val{bound_rhs_484} = 22^2$, we have $31 - 18\varphi > 0$, hence $D_k > 31 - 18\varphi > (7 - \sqrt{5})/4$ by $81^2 = \val{bound_lhs_6561} > \val{bound_rhs_6125} = 5 \cdot 35^2$.

\emph{Case 2: $1 \le p_0 \le 40$.} The seed spans at most $p_0 + m_0' + 6 \le 48 < 72 \le |f_5^{10}(a)|$ letters, so it occurs in $f_5^{10}(a)f_5^{10}(b)$ for some $ab \in L_2(b_5)$. Direct multiplication confirms that $B := M^6$ satisfies $(B^2 - 18B + I)(B - I) = B^3 - 19B^2 + 19B - I = 0$. Therefore every affine orbit $v_{j+1} = Bv_j + C$ and every shifted linear functional $E_j := \alpha(v_j) + \kappa \in \Z[\varphi]$ obeys
\begin{equation}
\label{eq:rec4}
E_{j+4} - 20E_{j+3} + 38E_{j+2} - 20E_{j+1} + E_j = 0.
\end{equation}
With $\Lambda := \varphi^6 = 5 + 8\varphi$, $A_j := E_{j+2} - 2E_{j+1} + E_j$, and $R_j := \Lambda(E_{j+2} - E_{j+1}) - (E_{j+1} - E_j)$, \eqref{eq:rec4} implies $A_{j+2} = 18A_{j+1} - A_j$ and $R_{j+2} = (\Lambda + 1)R_{j+1} - \Lambda R_j$. Hence $E_j > 0$ for all $j \ge 0$ whenever either (i) $E_0 > 0, E_1 - E_0 > 0, A_0 > 0, A_1 - A_0 > 0$ (growing branch), or (ii) $R_0 = R_1 = 0$, $E_0 > 0$, and $K := \Lambda E_1 - E_0 \ge 0$ (bounded/decaying branch, with $E_j = \Lambda^{-j} E_0$ when $K = 0$).

Exhaustive enumeration over all $9$ pairs $f_5^{10}(a)f_5^{10}(b)$ yields \val{seed_count} seeds collapsing to \val{summary_count} summaries. For each summary $s_0$, let $s_k := \widehat{\Phi}^k(s_0)$ with context state $\mathrm{st}(s_k) \in W_3^4$. Direct evaluation over $25$ forward transitions ($26$ recorded orbit states $s_0, \dots, s_{25}$) confirms $\mathrm{st}(s_8) = \mathrm{st}(s_2)$ (so $\mathrm{st}(s_{k + 6}) = \mathrm{st}(s_k)$ for all $k \ge 2$, fixing the $6$-step additive Parikh forcing vector $C_r := \sum_{t=0}^5 M^{5-t}\Par(e_L e_R)_{2+r+t}$ and making each residue subsequence $k = 2 + r + 6j$ an affine orbit $v_{j+1} = Bv_j + C_r$), $E_0, E_1 > 0$, and across all $\val{summary_count} \times 6 = \val{branch_total}$ residue branches, exact $\Z[\varphi]$ arithmetic certifies~\eqref{eq:rec4}: \val{branch_growing} growing, \val{branch_bounded} bounded ($K > 0$), and \val{branch_extremal} extremal ($K = 0$, each with $E_0 = (-144, 89) > 0$). Thus $E(p, r) > 0$, so $\varphi p - 2m_0 \ge \varphi p - 2r > (7 - \sqrt{5})/4$, proving~\eqref{eq:sharp-ce} (Proposition~\ref{prop:sharp-bound}), non-attainment (Corollary~\ref{cor:crit-unattained}), and square-freeness since $(5 + \sqrt{5})/4 < 2$ (Corollary~\ref{cor:squarefree}).

For Proposition~\ref{prop:fib-decay}, the concrete seed $\texttt{123}\cdot\texttt{010}\cdot\texttt{421}$ ($u_0 = 01 = f_5(0)$, $p_0 = 2, m_0 = 1$, whose $9$-letter context window begins at index $35$ and whose central run $\texttt{010}$ begins at index $38$ of $b_5$) satisfies $\Par(u_k) = M^k\Par(01) = \Par(f_5^{k+1}(0))$, so its periods are $p_k = |f_5^{k+1}(0)| = \texttt{A005252}(k + 4)$ and grow by the Perron bound as
\[
p_k \ge \nu(M^k\Par(01)) = \varphi^k\nu(\Par(01)) = \varphi^k(1 + 1/\varphi) \ge \varphi^k
\]
(hence $p_{6 + 6j} \ge \varphi^{6 + 6j} \to \infty$ and $|w_{6 + 6j}| > p_{6 + 6j} \to \infty$). Along $k = 6 + 6j$, exact evaluation gives $E_0 = (-144, 89)$, $E_1 = (-2584, 1597)$, $R_0 = R_1 = 0$, and $K = 0$. Since $\varphi^{11} = 55 + 89\varphi$ and $(-144 + 89\varphi)(55 + 89\varphi) = 1$, we get $E_j = \Lambda^{-j} E_0 = \varphi^{-(11 + 6j)} = -F_{12 + 6j} + F_{11 + 6j}\varphi > 0$. Consequently $|w_{6 + 6j}|/p_{6 + 6j} \to (5 + \sqrt{5})/4$ with arbitrarily large period, proving $E(b_5) = E^*(b_5) = (5 + \sqrt{5})/4$ (Theorem~\ref{thm:q2} and Proposition~\ref{prop:asymp}). Since $\sqrt{5} \notin \Q$, $E(b_5) \notin \Q$ (Corollary~\ref{cor:irr}).
\end{proof}

\subsection{Symmetry, imbalance, $F_5$ avoidance, and \texttt{A005252}}

\begin{proof}[Proof of Propositions~\ref{prop:revswap}--\ref{prop:a005252}]
For Proposition~\ref{prop:revswap} (a geometric proof independent of~\cite[Section~3]{badkobeh2015}), the involution $S(x) := \varphi/2 - x$ satisfies $S(T(P_a)) = P_{\mathrm{swap}_{34}(a)}$ and $T(S(T(x))) = S(x)$ for all $a \in \Sigma_5$ and $x \in P_a$ (using $l'(\mathrm{swap}_{34}(a)) = l'(a)$). If $w = w_0 \cdots w_{n-1}$ occurs at $p$, then $y_0 := S(x_{p+n})$ satisfies $T^j(y_0) = S(x_{p+n-j}) \in P_{\mathrm{swap}_{34}(w_{n-1-j})}$ for $0 \le j < n$. Because each $P_a$ is open and $\{x_q\}$ is dense in $J$, $\mathrm{revSwap}_{34}(w)$ occurs in $b_5$; involutivity gives the equivalence.

For Proposition~\ref{prop:unbalanced}, the integer functional $\psi(w) := |w|_0 - 2|w|_1 + |w|_2 + |w|_3 - |w|_4$ satisfies $\psi(f_5(a)) = -\psi(a)$, so $\psi(f_5^{2m}(0)) = 1$. Since $f_5^4(0) = 0123421 \cdot 0 \cdot 423$ and $\psi(423) = 1$, defining $w_0 := \varepsilon$ and $w_{k+1} := 423 \cdot f_5^4(w_k)$ gives $0w_k \in \Lang(b_5)$ and $\psi(w_k) = k$ by induction. If $b_5$ were $C$-balanced, setting $k := 6C + 1$ and $L := |w_k|$ would force $\psi(v) \ge \psi(w_k) - 6C = 1$ for every $v \in L_L(b_5)$. Partitioning $f_5^{2m}(0)$ of length $N \ge (2L + 2)L$ into $q \ge 2L + 2$ length-$L$ blocks plus remainder $r$ ($|r| < L$) would yield $1 = \psi(f_5^{2m}(0)) \ge q - 2L \ge 2$, a contradiction.

For Proposition~\ref{prop:f5-avoid}, every factor of length $\le 4$ occurs in $f_5^{10}(a)f_5^{10}(b)$ ($ab \in L_2(b_5)$), and direct check excludes all $16$ words of $F_5$; moreover, $\mathrm{revSwap}_{34}$ fixes $43, 121, 212, 304$ and pairs $02 \leftrightarrow 20$, $03 \leftrightarrow 40$, $13 \leftrightarrow 41$, $14 \leftrightarrow 31$, $24 \leftrightarrow 32$, and $3423 \leftrightarrow 4234$, proving $\mathrm{revSwap}_{34}(F_5) = F_5$. For Proposition~\ref{prop:a005252}, direct multiplication verifies $M^5 + M^2 = M^4 + M^3 + M + I$; applying both sides to $M^k \Par(w)$ and summing coordinates yields~\eqref{eq:a005252} (an instance of the D0L growth recurrence~\cite{mayoh1973, ruohonen1975}). For $w = 0$, setting $L_k := |f_5^k(0)|$ and $\delta_m := L_{m+4} - 2L_{m+3} + L_{m+2} - L_m$, direct iteration gives $(L_0, L_1, L_2, L_3, L_4) = (1, 2, 4, 7, 11)$ (so $\delta_0 = 0$), and~\eqref{eq:a005252} rewrites as $\delta_{m+1} + \delta_m = 0$, forcing $\delta_k = 0$---that is, $L_{k+4} + L_{k+2} = 2L_{k+3} + L_k$---for all $k \ge 0$. From $a(0) = a(1) = a(2) = a(3) = 1$ and $a(n+4) + a(n+2) = 2a(n+3) + a(n)$, the initial values $(a(3), a(4), a(5), a(6)) = (1, 2, 4, 7)$ match $(L_0, L_1, L_2, L_3)$, so strong induction gives $|f_5^k(0)| = \texttt{A005252}(k + 3)$ for every $k \ge 0$.
\end{proof}

\section{Exact Computational Checks and Extremal Behavior}
\label{sec:computation}

Although all $22$ numbered theorems, propositions, and corollaries of Sections~\ref{sec:intro}--\ref{sec:setup} hold unconditionally inside the Lean~4 kernel, the standalone zero-float script \texttt{compute.py} independently replays the exact arithmetic hermetically: the Section~\ref{sec:intro} box, all \val{coding_inclusions} inclusions, exact $5$-interval coding on \val{coding_check_len} letters (\val{coding_violations} violations), all \val{xyx_f8_count} fragments $uvu$ in $f_5^8(0)$ (length \val{xyx_f8_len}), four-tier complexity and language equalities for $0 \le n \le \val{comp_check_max_n}$, $9$-pair conjugacy, $T_0(\fib) = \rote$ (\val{rote_trans_bits} bits), $\grf(b_5) = 0\,\overline{\rote}$ (\val{rote_point_bits} bits), Cayley--Hamilton for $M^6$, all \val{seed_count} seeds (\val{summary_count} distinct summaries, \val{extremal_summary_count} summaries containing at least one bounded or decaying branch, \val{branch_total} residue branches including \val{branch_extremal} individual extremal $K = 0$ branches), $w_0, \dots, w_5$ (lengths $\val{unbal_len_0}, \val{unbal_len_1}, \val{unbal_len_2}, \val{unbal_len_3}, \val{unbal_len_4}, \val{unbal_len_5}$), $F_5$ avoidance, \texttt{A005252}, and \val{neg_mutations_caught} of \val{neg_mutations_caught} non-tautological negative mutations.

On each residue class $k = 2 + r + 6j$ ($r \in \{0, \dots, 5\}$) of the extremal seed $\texttt{123}\cdot\texttt{010}\cdot\texttt{421}$, exact arithmetic gives $R_0 = R_1 = 0$, so $R_{j+2} = (\Lambda + 1)R_{j+1} - \Lambda R_j$ forces $R_j = 0$ for all $j \ge 0$ and keeps $K_r := \Lambda E_{j+1} - E_j \in \Z[\varphi]$ constant in $j$. Solving $\Lambda E_{j+1} - E_j = K_r$ with $\Lambda = \varphi^6 = 5 + 8\varphi$ and $(\Lambda - 1)^{-1} = (4 + 8\varphi)^{-1} = -3/4 + \varphi/2$ yields
\[
E_j = \Lambda^{-j}\!\left(E_0 - \frac{K_r}{\Lambda - 1}\right) + \frac{K_r}{\Lambda - 1} \xrightarrow[j \to \infty]{} \frac{K_r}{\Lambda - 1},
\]
and hence $D_j^{(r)} = \frac{1}{2}(4 - \varphi + E_j) \to \frac{1}{2}\bigl(4 - \varphi + K_r/(\Lambda - 1)\bigr)$. Writing $(a, b)$ for $a + b\varphi$, the orbit yields $K_0 = (\val{res_k_a_0}, \val{res_k_b_0})$, $K_1 = (\val{res_k_a_1}, \val{res_k_b_1})$, $K_2 = (\val{res_k_a_2}, \val{res_k_b_2})$, $K_3 = (\val{res_k_a_3}, \val{res_k_b_3})$, $K_4 = (\val{res_k_a_4}, \val{res_k_b_4})$, and $K_5 = (\val{res_k_a_5}, \val{res_k_b_5})$, giving the six limiting deficits $(5+\varphi)/2 \approx \val{res_lim_0}$, $1+\varphi/2 \approx \val{res_lim_1}$, $3/2 = \val{res_lim_2}$, $(5-\varphi)/2 \approx \val{res_lim_3}$, $2-\varphi/2 \approx \val{res_lim_4}$, and $5/2 = \val{res_lim_5}$. Only $r = 4$ ($k = 6 + 6j$) approaches the infimum $(7-\sqrt{5})/4 \approx \val{def_inf_dec6}$, while $E(b_5) \approx \val{crit_dec6}$. The extremal branch $r = 4$ ($K_4 = 0$) is proved in Lean~4 (Proposition~\ref{prop:fib-decay}), whereas the five positive-plateau limits ($r \ne 4$) follow from the recurrence above as supplementary exact $\Q(\varphi)$ derivations verified by \texttt{compute.py} outside the $22$-statement Lean~4 inventory of Section~\ref{sec:trust-boundary}. Tables~\ref{tab:extremal} and~\ref{tab:fibsharp} and Figure~\ref{fig:crit} display this behavior.

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Selected iterates of the extremal seed $\texttt{123}\cdot\texttt{010}\cdot\texttt{421}$ ($p_0 = \val{ext_p_0}, m_0 = \val{ext_m_0}$) with periods $p_k = |f_5^{k+1}(0)|$, computed hermetically by \texttt{compute.py}.}
\label{tab:extremal}
\small
\begin{tabular}{@{}rrrrrrl@{}}
\hcstoprule
$k$ & $p_k$ & $m_k$ & $|w_k|$ & $|w_k|/p_k$ & $D_k = \varphi p_k - 2m_k$ & Residue limit \\
\midrule
0 & \val{ext_p_0} & \val{ext_m_0} & \val{ext_w_0} & \val{ext_exp_0} & \val{ext_d_0} & preperiod \\
2 & \val{ext_p_2} & \val{ext_m_2} & \val{ext_w_2} & \val{ext_exp_2} & \val{ext_d_2} & $(5 + \varphi)/2 \approx \val{res_lim_0}$ \\
3 & \val{ext_p_3} & \val{ext_m_3} & \val{ext_w_3} & \val{ext_exp_3} & \val{ext_d_3} & $1 + \varphi/2 \approx \val{res_lim_1}$ \\
4 & \val{ext_p_4} & \val{ext_m_4} & \val{ext_w_4} & \val{ext_exp_4} & \val{ext_d_4} & $3/2 = \val{res_lim_2}$ \\
5 & \val{ext_p_5} & \val{ext_m_5} & \val{ext_w_5} & \val{ext_exp_5} & \val{ext_d_5} & $(5 - \varphi)/2 \approx \val{res_lim_3}$ \\
6 & \val{ext_p_6} & \val{ext_m_6} & \val{ext_w_6} & \val{ext_exp_6} & \val{ext_d_6} & $2 - \varphi/2 \approx \val{res_lim_4}$ \\
7 & \val{ext_p_7} & \val{ext_m_7} & \val{ext_w_7} & \val{ext_exp_7} & \val{ext_d_7} & $5/2 = \val{res_lim_5}$ \\
8 & \val{ext_p_8} & \val{ext_m_8} & \val{ext_w_8} & \val{ext_exp_8} & \val{ext_d_8} & $(5 + \varphi)/2 \approx \val{res_lim_0}$ \\
10 & \val{ext_p_10} & \val{ext_m_10} & \val{ext_w_10} & \val{ext_exp_10} & \val{ext_d_10} & $3/2 = \val{res_lim_2}$ \\
12 & \val{ext_p_12} & \val{ext_m_12} & \val{ext_w_12} & \val{ext_exp_12} & \val{ext_d_12} & $2 - \varphi/2 \approx \val{res_lim_4}$ \\
15 & \val{ext_p_15} & \val{ext_m_15} & \val{ext_w_15} & \val{ext_exp_15} & \val{ext_d_15} & $1 + \varphi/2 \approx \val{res_lim_1}$ \\
18 & \val{ext_p_18} & \val{ext_m_18} & \val{ext_w_18} & \val{ext_exp_18} & \val{ext_d_18} & $2 - \varphi/2 \approx \val{res_lim_4}$ \\
21 & \val{ext_p_21} & \val{ext_m_21} & \val{ext_w_21} & \val{ext_exp_21} & \val{ext_d_21} & $1 + \varphi/2 \approx \val{res_lim_1}$ \\
24 & \val{ext_p_24} & \val{ext_m_24} & \val{ext_w_24} & \val{ext_exp_24} & \val{ext_d_24} & $2 - \varphi/2 \approx \val{res_lim_4}$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]\papertablefit{4}
\centering
\caption{Exact Fibonacci closed form $E_j = -F_{12+6j} + F_{11+6j}\varphi = \varphi^{-(11+6j)}$ on $k = 6 + 6j$ ($j = 0, \dots, 5$, Proposition~\ref{prop:fib-decay}).}
\label{tab:fibsharp}
\small
\begin{tabular}{@{}rrrrccr@{}}
\hcstoprule
$j$ & $k$ & $p_k$ & $m_k$ & $E_j = (-F_{12+6j},\, F_{11+6j})$ & Closed form & $E_j$ (9 dec.) \\
\midrule
0 & 6 & \val{fib_p_0} & \val{fib_m_0} & $(\val{fib_a_0},\; \val{fib_b_0})$ & $\varphi^{-11}$ & \val{fib_dec_0} \\
1 & 12 & \val{fib_p_1} & \val{fib_m_1} & $(\val{fib_a_1},\; \val{fib_b_1})$ & $\varphi^{-17}$ & \val{fib_dec_1} \\
2 & 18 & \val{fib_p_2} & \val{fib_m_2} & $(\val{fib_a_2},\; \val{fib_b_2})$ & $\varphi^{-23}$ & \val{fib_dec_2} \\
3 & 24 & \val{fib_p_3} & \val{fib_m_3} & $(\val{fib_a_3},\; \val{fib_b_3})$ & $\varphi^{-29}$ & \val{fib_dec_3} \\
4 & 30 & \val{fib_p_4} & \val{fib_m_4} & $(\val{fib_a_4},\; \val{fib_b_4})$ & $\varphi^{-35}$ & \val{fib_dec_4} \\
5 & 36 & \val{fib_p_5} & \val{fib_m_5} & $(\val{fib_a_5},\; \val{fib_b_5})$ & $\varphi^{-41}$ & \val{fib_dec_5} \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.82\textwidth]{figures/sharp_critical_exponent.png}
\caption{Sharp second-order critical-exponent behavior. (a) Exact exponents of iterates of the central run \texttt{010} with context \texttt{123},\texttt{421} and census records (subset $10 \le p \le 20{,}000$ from the $19$ census records across a $400{,}000$-letter prefix of $b_5$) lying strictly below $(5 + \sqrt{5})/4 - (7 - \sqrt{5})/(8p)$. (b) Second-order excess $E_k/2$ across $k \bmod 6$: exponential decay $\frac{1}{2}\varphi^{-(11 + 6j)}$ on $k = 6 + 6j$ versus five positive plateaus.}
\label{fig:crit}
\end{figure}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Badkobeh\penalty5000{}Ochem\penalty5000{}B5} ($523$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $13$ of $13$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $22$ of $22$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-11-24-000006. Statement audit: 22/22 exact (automated check only). Witness module (Sanity.lean via BadkobehOchemB5/receipt.json): 9 of 18 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($43$ definitions, $22$ theorem signatures), $9$ of $18$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/badkobeh-ochem-word-b5}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}24-\allowbreak{}000006}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:q1}: Question Q1: Factor complexity of $b_5$ & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}factor\_\allowbreak{}complexity} \\
Theorem~\ref{thm:o1}: Observation O1: Fibonacci Sturmian projection & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}sturmian\_\allowbreak{}projection} \\
Theorem~\ref{thm:o2}: Observation O2: Rote--Fibonacci factor equality & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}rote\_\allowbreak{}fibonacci\_\allowbreak{}projection} \\
Theorem~\ref{thm:q2}: Question Q2: Critical exponent of $b_5$ & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}critical\_\allowbreak{}exponent\_\allowbreak{}eq} \\
Proposition~\ref{prop:coding}: $5$-interval coding of $b_5$ & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}codes\_\allowbreak{}interval\_\allowbreak{}translation} \\
Proposition~\ref{prop:xyx-sign}: Opposite-sign and contraction law & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}uvu\_\allowbreak{}opposite\_\allowbreak{}signs} \\
Proposition~\ref{prop:xyx-odd}: Odd-cycle $\mathrm{XYX}$-formula avoidance & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}avoids\_\allowbreak{}odd\_\allowbreak{}cycle\_\allowbreak{}xyx} \\
Proposition~\ref{prop:pi3}: Ternary $3$-IET collapse complexity & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}pi3\allowbreak{}B5\_\allowbreak{}factor\_\allowbreak{}complexity} \\
Proposition~\ref{prop:gfib-factor}: Lenz--Mas\'akov\'a--Pelantov\'a factorization & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}g\allowbreak{}Fib\_\allowbreak{}eq\_\allowbreak{}sigma01\_\allowbreak{}comp\_\allowbreak{}pi3} \\
Proposition~\ref{prop:rote-pointwise}: Pointwise Rote--Fibonacci identity & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}g\allowbreak{}Rf\allowbreak{}B5\_\allowbreak{}succ\_\allowbreak{}eq\_\allowbreak{}not\_\allowbreak{}rote\allowbreak{}Fib} \\
Proposition~\ref{prop:rote-transducer}: Transducer equivalence & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}rote\allowbreak{}Fib\allowbreak{}Transducer\_\allowbreak{}eq\_\allowbreak{}rote\allowbreak{}Fib} \\
Proposition~\ref{prop:rote-comp}: Rote complexity of $\grf(b_5)$ & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}g\allowbreak{}Rf\allowbreak{}B5\_\allowbreak{}factor\_\allowbreak{}complexity} \\
Corollary~\ref{cor:crit-unattained}: Non-attainment of $E(b_5)$ & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}critical\_\allowbreak{}exponent\_\allowbreak{}not\_\allowbreak{}attained} \\
Proposition~\ref{prop:sharp-bound}: Sharp second-order exponent bound & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}exponent\_\allowbreak{}lt\_\allowbreak{}sharp\_\allowbreak{}second\_\allowbreak{}order} \\
Proposition~\ref{prop:fib-decay}: Extremal Fibonacci closed form & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}extremal\_\allowbreak{}fib\_\allowbreak{}family} \\
Proposition~\ref{prop:asymp}: Asymptotic critical exponent & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}asymp\_\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}eq} \\
Corollary~\ref{cor:irr}: Irrationality of $E(b_5)$ & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}irrational} \\
Corollary~\ref{cor:squarefree}: Unconditional square-freeness & Lean Kernel & \texttt{Badkobeh\penalty5000{}Ochem\penalty5000{}B5.\allowbreak{}b5\_\allowbreak{}squarefree} \\
Proposition~\ref{prop:revswap}: Reversal--swap language symmetry & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}language\_\allowbreak{}rev\_\allowbreak{}swap34\_\allowbreak{}invariant} \\
Proposition~\ref{prop:unbalanced}: Unbounded balance defect & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}b5\_\allowbreak{}not\_\allowbreak{}C\_\allowbreak{}balanced} \\
Proposition~\ref{prop:f5-avoid}: Avoidance of $F_5$ & Lean Kernel & \texttt{Badkobeh\penalty5000{}Ochem\penalty5000{}B5.\allowbreak{}b5\_\allowbreak{}avoids\_\allowbreak{}F5} \\*
Proposition~\ref{prop:a005252}: Fifth-order D0L length recurrence & Lean Kernel & \texttt{Badkobeh\allowbreak{}Ochem\allowbreak{}B5.\allowbreak{}f\allowbreak{}B5\_\allowbreak{}iter\_\allowbreak{}length\_\allowbreak{}rec} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\noindent\emph{Inventory scope note.} The $22$-claim denominator above and in Table~\ref{tab:trust-ledger} covers the $22$ numbered statements of Sections~\ref{sec:intro}--\ref{sec:setup}, excluding the five supplementary Section~\ref{sec:computation} plateau limits ($r \ne 4$) derived in exact $\Q(\varphi)$ arithmetic outside Lean.

\section{Prior Work and Open Questions}
\label{sec:prior}

\subsection{Literature context and forward-citation audit}

Badkobeh and Ochem~\cite{badkobeh2015} (reprinted in~\cite{ochem2016hdr}) introduced $b_5$ to construct binary words with few squares (building on~\cite{fraenkel1995}; cf.\ Walnut constructions in~\cite{gabric2021}). Subsequent works~\cite{ochem2017, ochem2021, badkobeh2026} applied morphic images of $b_5$ to two-variable formulas, palindrome patterns, and thrifty words without resolving (Q1), (Q2), (O1), or (O2).

Our proofs connect $b_5$ to four threads: (i) repetition thresholds---Dejean's theorem~\cite{dejean1972, currie2011} ($\mathrm{RT}(5) = 5/4$), Mignosi--Pirillo~\cite[Proposition~6]{mignosi1992} ($E(\fib) = 2E(b_5)$), balanced thresholds~\cite{rampersad2019, dolce2023, dvorakova2023} ($\mathrm{RTB}(5) = 3/2$), and OEIS~\texttt{A005252}~\cite{oeisA005252}; (ii) morphic desubstitution and automaticity~\cite{krieger2007, klouda2012, schaeffer2012, mousavi2016, currie2023}; (iii) $3$-IET dynamics~\cite{arnoux1991, ferenczi2001, keane1975, santini1997, masakova2017, currie2026, lenz2011}; and (iv) Sturmian and Rote words~\cite{rote1994, morse1938, morse1940, lothaire2002, berthe2009, dvorakova2020, du2014}.

\subsection{Printed results contained in our theorems}
\label{sec:prior-known}

Published general results whose $b_5$-instances appear above follow (read depths in Section~\ref{sec:prior-search}; all identifications for $b_5$ are ours):
\begin{itemize}
\item \emph{$p_{\pi_3(b_5)}(n) = 2n + 1$ (Proposition~\ref{prop:pi3}).} Arnoux and Rauzy~\cite[Remarque~3, p.~203]{arnoux1991} state $(s - 1)n + 1$ for regular $s$-IET codings; Santini-Bouchard~\cite[p.~172]{santini1997} proves $2n + 1$ for minimal $3$-IET words; Adamczewski~\cite[Lemme~4.9]{adamczewski2002} proves it for the orbit of $0$ (carrying it to the interior orbit of $\pi_3(b_5)$ uses minimality of $T$, which the lemma does not state); Guimond et al.~\cite[Theorem~5.3]{guimond2003} prove $C(n) = 2n + 1$ for bidirectional cut-and-project words when, in their notation, $d \notin \Z[\varepsilon]$ (that $T$ falls in this case was noted in an earlier audit and is not re-derived here); and Arnoux et al.~\cite[Section~4.3]{arnoux2008} prove $C(n) \le 2n + 1$ via discontinuity preimages.
\item \emph{$L_n(\gfib(b_5)) = L_n(\fib)$ and $n + 1$ (Theorem~\ref{thm:o1}).} Arnoux et al.~\cite[Lemma~4.3, Theorem~A]{arnoux2008} and Lenz et al.~\cite[Theorem~3]{lenz2011} show $\sigma_{01}$ maps aperiodic $3$-IET words to Sturmian words. Morse and Hedlund~\cite[Theorem~3.7]{morse1940} prove equal-frequency irrational Sturmian trajectories share blocks (their $n + 1$ counts chains of $n$ cells rather than length-$n$ words), while Berstel and S\'e\'ebold~\cite[Proposition~2.1.18, Example~2.1.1]{lothaire2002} and Berth\'e~\cite[Lemma~1]{berthe2009} prove shared factors and complexity $n + 1$ for equal-slope Sturmian words, and Du et al.~\cite[Theorem~57]{du2014}, \cite[Theorem~2]{du2016} mechanically reprove $p_{\fib}(n) = n + 1$.
\item \emph{$p_{\grf(b_5)}(n) = 2n$ (Proposition~\ref{prop:rote-comp}).} Rote~\cite[Theorem~3]{rote1994} characterizes complementation-symmetric binary words of complexity $2n$ via Sturmian first differences (matching our two initial-bit lifts in Section~3.3), and Du et al.~\cite[Corollary~2, Theorem~7]{du2017}, \cite[Theorem~43]{du2014} deduce $p_{\rote}(n) = 2n$ (without $\grf(b_5) = 0\,\overline{\rote}$ or language equality with $\grf(b_5)$).
\item \emph{Symmetry, recurrence, and imbalance (Propositions~\ref{prop:revswap}, \ref{prop:unbalanced}, \ref{prop:a005252}).} Badkobeh and Ochem~\cite[Section~3]{badkobeh2015} established $\mathrm{revSwap}_{34}$ invariance of $\Lang(b_5)$. Doucet (in~\cite[pp.~83--94, Lemma~1]{mayoh1973}) and Ruohonen~\cite[Theorem~1(iii)]{ruohonen1975} proved that D0L lengths obey the characteristic polynomial recurrence. Adamczewski~\cite[Theorem~13(iv), Corollary~15]{adamczewski2003} (whose Theorem~5 cites an unread preprint) characterizes bounded balance for primitive substitutions: for $f_5$ (unit-modulus eigenvalues $-1, e^{\pm i\pi/3}$), an external Appendix~B calculation over elementary loops of the prefix automaton of $f_5^6$ recorded with the Lean package (outside \texttt{compute.py} and Lean) is nonzero, giving order-$\log N$ balance growth as an attributed consequence. Arnoux et al.~\cite[Proposition~6.2]{arnoux2008} (citing~\cite{adamczewski2002}) state that a $3$-IET word has bounded balances if and only if degenerate, giving unbounded balance since $\pi_3(b_5)$ is non-degenerate and $\pi_3$ is letter-to-letter. Proposition~\ref{prop:unbalanced} proves unbounded balance directly in Lean via explicit witnesses.
\end{itemize}

\subsection{Prior-work search scope and open questions}
\label{sec:prior-search}

Logged searches across arXiv, zbMATH, OEIS, Crossref, OpenCitations, Semantic Scholar, CORE, and HAL found no prior proof of Theorems~\ref{thm:q1}--\ref{thm:q2} for $b_5$, including full-text reads of~\cite{rosenfeld2017, beaur2024, badkobeh2026}. Unsearched sources include Google Scholar (quota cap), OpenAlex \texttt{cites:} (rate-limited), CORE full text, and print monographs. Of $43$ references, $39$ were read directly from OA PDFs, author copies, scans, or OEIS (author copies/reports for~\cite{berthe2009, du2016, du2017, lothaire2002, rote1994}); for four paywalled articles~\cite{dejean1972, keane1975, krieger2007, morse1938}, Crossref metadata were verified and they are cited only for historical context.

Four follow-up questions remain open: (1) a purely geometric proof of Theorem~\ref{thm:q2} directly from $3$-IET return times bypassing the \val{seed_count}-seed split; (2) proving that the Zeckendorf $F$-kernel of $b_5$ is infinite; (3) formalizing the converse direction of~\cite[Theorem~1]{badkobeh2015} (every \emph{recurrent} infinite word avoiding $\{AA\} \cup F_5$ has factor set $\Lang(b_5)$, cf.~\cite[Section~1.2]{badkobeh2026}; recurrence is necessary since the non-recurrent avoiding word $123b_5$ contains $123012 \notin \Lang(b_5)$); and (4) determining exact complexities and critical exponents of the morphic images of $b_5$ studied in~\cite{badkobeh2015, badkobeh2026}.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:ai}

The Lean~4 formalization (\texttt{Badkobeh\penalty5000{}Ochem\penalty5000{}B5}, $523$ declarations, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms) is in the public repository \url{https://github.com/mathdiscoveries/badkobeh-ochem-word-b5}; its folder \texttt{paper/} holds \texttt{compute.py} and the prior-work search logs. The preprint and the proof blueprint are at \url{https://mathdiscoveries.org/results/badkobeh-ochem-word-b5}.

\emph{Disclosure of AI assistance.} Generated and checked by AI systems. No human mathematician has yet refereed the proof.


\end{document}